\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=1.03in,right=1.03in,top=1in,bottom=1in,headheight=14pt,headsep=20pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools,newtxtext,newtxmath}
\usepackage{microtype,bbm,booktabs,enumitem,needspace,xcolor,fancyhdr,titlesec,longtable,array,calc}
\definecolor{teal}{HTML}{086458}
\definecolor{ink}{HTML}{182C40}
\definecolor{muted}{HTML}{566678}
\usepackage[linkcolor=teal,citecolor=teal,urlcolor=teal,colorlinks,bookmarksopen,pdftitle={The exact minimax cutoff for Plurality with unobserved voters},pdfauthor={Joshua Nunley}]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{2pt}}
\setlist{leftmargin=1.6em,topsep=4pt,itemsep=3pt}
\titleformat{\section}{\color{ink}\fontsize{18}{20}\selectfont\bfseries}{\color{teal}\sffamily\thesection}{0.65em}{}
\titleformat{\subsection}{\color{teal}\sffamily\bfseries\fontsize{12.5}{15}\selectfont}{}{0pt}{}
\titlespacing*{\section}{0pt}{16pt}{9pt}
\titlespacing*{\subsection}{0pt}{10pt}{4pt}
\renewcommand{\subsectionmark}[1]{}
\begin{document}
\color{ink}

\begingroup
\setlength{\parskip}{1pt}
{\fontsize{23}{26}\selectfont\bfseries The exact minimax cutoff for Plurality\\with unobserved voters\par}
\vspace{8pt}
{\large Joshua Nunley\par}
\endgroup
\vspace{4pt}

\textbf{Abstract.}
How much of an electorate can be missing before it is suboptimal to choose a sample winner? We observe $n$ independent first choices from the covered part of the population. The remaining fraction $\varepsilon$ may support any of the $m$ candidates. Loss is the shortfall in population support of the chosen candidate. Let $M$ be the largest count in $n$ uniform draws on $m$ names. Plurality with uniform ties minimizes worst expected loss exactly when
\[
                 \varepsilon\le \frac{m-1}{m\,\mathbb E M-n+m-1}.
\]
At and above this threshold the minimax loss is $\varepsilon(1-1/m)$, the value with perfect knowledge of the covered population. An optimal rule replaces each ballot independently by a uniform draw with a prescribed probability before counting. At equality every optimal rule selects a sample winner. Above it every optimal rule sometimes selects a candidate with fewer votes. The proof covers every finite $m$ and $n$ and includes computer-assisted inequalities.

\section{The decision problem and main results}\label{s1}\markright{The cutoff}

A sample can point to the wrong candidate even when it represents its own population perfectly. A lead among the voters it covers may be smaller than the support a rival could gain among the voters it misses. This raises two questions. When does sampling increase worst expected regret relative to knowing the covered shares? When should a decision maker stop following the largest sample count? We show that the two questions have the same threshold, with different behavior at equality.

There are $m\ge2$ candidates. We observe $n\ge1$ independent first choices with distribution $p$ on these candidates. The covered group forms a fraction $1-\varepsilon$ of the population, with $0\le\varepsilon<1$ known. The remaining voters have an unrestricted distribution $v$. A rule may use the ordered sample and independent randomization. If it chooses $J$, its loss is $\max_i s_i-s_J$, where $s=(1-\varepsilon)p+\varepsilon v$. The two distributions are fixed before sampling.

Write $q_j(p)=\Pr_p(J=j)$, set $d=\varepsilon/(1-\varepsilon)$ and measure regret in units of the covered population. The worst expected regret of the rule in these units is
\[
 \mathcal R_d(q)=\max_{p,i}\left[p_i-\sum_j p_jq_j(p)+d(1-q_i(p))\right].
\]
Indeed, for each comparison name $i$ the worst $v$ puts all its mass on $i$. Write $V_d=\min_q\mathcal R_d(q)$, with the minimum over rules. Both extrema exist by compactness and continuity. Multiply by $1-\varepsilon$ to return to population fractions.

Plurality selects uniformly among the candidates with the largest sample count. Let $Q_j$ be its choice probabilities, $T=\sum_jp_jQ_j$, $u=1/m$, and $\mathbf u=(u,\ldots,u)$. For the largest count $M$ under $\mathbf u$, set
\[
       c_m=\frac{m\,\mathbb E_{\mathbf u}M-n}{m-1},
       \qquad d_*=\frac1{c_m},\qquad \varepsilon_*=\frac1{1+c_m}.
\]
Counting the ballots agreeing with the first gives $\mathbb E_{\mathbf u}M\ge 1+(n-1)/m$, so $c_m\ge1$. Section~\ref{s17} gives a recurrence for the expectation.

\Needspace{9\baselineskip}
\textbf{Theorem 1 (Optimal decisions).}
For every $m,n$, Plurality is minimax if and only if $0\le d\le d_*$. If $d\ge d_*$, independently retain each observation with probability $d_*/d$ and otherwise replace it by a fresh uniform name. Applying Plurality to the resulting sample is minimax.

\Needspace{8\baselineskip}
\textbf{Theorem 2 (Value and worst comparisons).}
The equality $V_d=d(1-u)$ holds if and only if $d\ge d_*$. For $0\le d<d_*$ the value is strictly larger, and at every maximizing pair $(p,i)$ for Plurality the comparison name leads strictly, $p_i>p_j$ for every $j\ne i$.

\textbf{Example.}
With two names and three votes, $M=3$ with probability $1/4$ and $M=2$ otherwise. Thus $c_2=3/2$ and $\varepsilon_*=2/5$. If half the electorate is missing, retain each vote with probability $2/3$. The optimal regret is $1/4$ in population fractions.

\subsection{The value with exact knowledge of the covered shares}

In this benchmark the rule knows $p$ and the missing share $\varepsilon$, while $v$ remains unknown. At $\mathbf u$, some $q_i\le u$, forcing regret at least $d(1-u)$ even with $p$ known. For $d>0$ choose $\lambda$ so that the probabilities $q_i=(p_i-\lambda)_+/d$ sum to one. Then $p_i-dq_i\le\lambda$ and $\sum_jp_jq_j=\lambda+d\sum_jq_j^2$. Since $\sum_jq_j^2\ge u$, the regret bound follows. At $d=0$ one can simply select a leader.

\subsection{Why the threshold is necessary}

\textbf{Proposition 3 (Response of every rule attaining the benchmark).}
Suppose $d>0$ and $\mathcal R_d(q)\le d(1-u)$. For every vector $w$ with $\sum_iw_i=0$,
\[
       q(\mathbf u)=\mathbf u,\qquad D_w q(\mathbf u)=w/d,\qquad
       \mathbb E_{\mathbf u}X_J=\frac nm+\frac{1-u}{d},
\]
where $X_j$ counts votes for $j$ in the original sample. In particular $d\ge d_*$.

\textbf{Proof.}
At $\mathbf u$ the regret bound requires $q_i\ge u$ for each $i$, so all are equal. Each comparator's regret is maximal there. The probabilities $q_i$ are polynomials in $p$, and the derivative of $p^\top q(p)$ vanishes along $w$ at $\mathbf u$ since $\sum_iq_i=1$. Differentiating gives $w_i-dD_wq_i=0$. In the direction $e_i-\mathbf u$ the likelihood score of the sample is $mX_i-n$. Hence
\[
      (1-u)/d=\mathbb E_{\mathbf u}\!\left[\mathbbm1_{\{J=i\}}(mX_i-n)\right].
\]
Sum over $i$ and divide by $m$. Since $X_J\le M$, the claimed restriction on $d$ follows. \hfill$\square$

\textbf{Corollary 4 (Selection at and above the threshold).}
Under the proposition's hypothesis the expected shortfall in the selected count is
\[
                \mathbb E_{\mathbf u}(M-X_J)=(1-u)(c_m-1/d).
\]
At $d=d_*$ every such rule selects a highest-count name with probability one on every ordered sample, since each sample has positive uniform probability. A rule invariant to ballot order and equivariant under renaming must then use uniform ties. At $d>d_*$ each such rule sometimes chooses a strictly lower count. Indeed, the probability of this event under uniform draws is at least $(1-u)(c_m-1/d)/n$. Theorem~2 ensures that these conclusions apply to every minimax rule in the stated range.

\subsection{Proof of Theorems 1 and 2 given two comparisons}

Let $E_i=p_i-T-d(Q_i-u)$ be the excess over the benchmark. The two global statements we prove for Plurality are
\begin{align}
  Q_i+c_m(T-p_i)&\ge u &&\text{for all }p,i, \tag{A}\label{eq:endpoint}\\
  p_i&>\max_{j\ne i}p_j &&\text{at each maximizer of }E_i\text{ over }p,i,\quad 0\le d<d_*.
  \tag{B}\label{eq:leader}
\end{align}
The first states exactly that $E_i\le0$ at the cutoff. To see locally why this cutoff occurs, differentiate $Q_i$ at $\mathbf u$ in the direction $e_i-\mathbf u$. On a win $X_i=M$, and by symmetry the chance that $i$ wins conditional on $M$ is $1/m$. Thus the derivative is $\mathbb E_{\mathbf u} M-n/m=(1-u)c_m$. The derivative of $T$ vanishes. The resulting derivative of $E_i$ is $(1-u)(1-dc_m)$. Since $E_i=0$ at $\mathbf u$, a small lead gives positive excess below the cutoff, and a small deficit does so above it.

For $d\ge d_*$ write $\rho=d_*/d$. The modified ballots are independent with law $p'=\rho p+(1-\rho)\mathbf u$. At fixed $v$, every difference of coordinates of $p'+d_*v$ is $\rho$ times the corresponding difference for $p+dv$. By \eqref{eq:endpoint} the replacement rule therefore has regret at most $d_*(1-u)/\rho=d(1-u)$. The uniform lower bound proves equality. At $d=d_*$ every observation is retained.

For $d<d_*$ take a maximizing pair $(p,i)$, put all missing support on $i$, and uniformly permute the names in this state. By \eqref{eq:leader} the target shares are ordered like the observed shares. Given any sample of positive prior predictive probability, a candidate of largest count maximizes posterior expected target support. Indeed, pair each assignment of shares with its transposition of two names. The assignment placing the larger observed share at the larger count has at least as large a likelihood. Equal counts give equal likelihood, and zero shares cause no difficulty. Plurality therefore minimizes average loss under this prior. Its loss in expectation is constant on the orbit, so the minimum average loss equals its worst loss. This proves minimaxity and completes both deductions. \hfill$\square$

\subsection{Related work}

The classical multinomial selection problem asks for a procedure that selects a most probable cell with high probability \cite{bem}. Regret weights a selection error by the population support it costs. With complete coverage, the permutation argument for choosing an empirical maximizer is closely related to Lehmann's invariance argument \cite{lehmann} and its use by Masten \cite{masten} in a limiting experiment for choice among many treatments. In social choice, Lu and Boutilier \cite{lu} optimize regret over completions of partially elicited preferences. Here the observed voters supply a random sample and the uncovered group introduces an additional distributional uncertainty.

For two names the threshold has a precise precedent. Stoye studies finite samples with missing outcomes \cite{missing} and choice with several treatments \cite{many}. In the binomial experiment with limited validity \cite[Proposition~7 and Corollary~8, pp.~19--20 of the April 2011 version]{limited}, take $a=1-\varepsilon$, $b=\varepsilon$ and $\Delta=2p_1-1$. His $2\gamma_n$ equals $\mathbb E|2\,\mathrm{Bin}(n,1/2)-n|=c_2(n)$. For even $n$ the last fair sign leaves the expected absolute displacement unchanged, since the previous displacement is odd. Thus his condition $b\le a/(2\gamma_n)$ gives $d\le d_*$. His rule can randomize over sample sizes. Our rule independently replaces ballots.

Chen and Guggenberger \cite{cg} study finitely many treatments under matched assignment and explain why random assignment can change the answer. Here a single multinomial observation records a first choice. For $m>2$ the issue is whether the response at the uniform law suffices against every point on the simplex, including its proper faces.

\subsection{How the proof works}

Two arguments meet in Section~\ref{s4}. Sections~\ref{s7}--\ref{s10} prove pivot comparisons that Sections~\ref{s2} and \ref{s3} use to exclude an intermediate comparison name. Section~\ref{s6} controls a smallest share. Section~\ref{s5} treats short samples.

For a leading comparison name, Section~\ref{s11} concentrates the other shares. Start with its independent integer calculation for $5\le n\le100$. For larger $n$, Section~\ref{s15} compares uniform fields using Sections~\ref{s16}--\ref{s18} and the finite calculation. Section~\ref{s14} uses this comparison at a tie. Section~\ref{s13} passes from ties to strict leads, and Section~\ref{s12} handles equal rivals. Section~\ref{s11} assembles the bounds. Equation numbers are local to each section.

\renewcommand{\contentsname}{Guide to the proof}
\begingroup\normalsize\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\tableofcontents
\endgroup

\subsection{Reading the cutoff}
The following entries are the largest missing fractions, in percent, for which ordinary Plurality is minimax. Rows give the number of candidates $m$, and columns give the sample size $n$. Each entry uses the uniform maximum and is rounded to two decimal places.
\begin{center}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}rrrrrrrr@{}}
\toprule
$m\backslash n$ & 3 & 4 & 5 & 10 & 20 & 30 & 50\\
\midrule
2  &40.00&40.00&34.78&28.89&22.10&18.75&15.12\\
3  &42.86&39.13&37.50&29.50&23.09&19.70&16.02\\
5  &45.45&40.98&38.34&31.30&24.69&21.25&17.40\\
10 &47.62&44.25&41.14&33.98&27.19&23.64&19.61\\
50 &49.50&48.58&47.34&40.12&33.62&30.14&25.89\\
\bottomrule
\end{tabular*}
\end{center}
For a fixed field the threshold is nonincreasing in $n$. The next uniform vote hits a current leader with probability at least $1/m$, so $\mathbb E_{\mathbf u} M-n/m$ cannot decrease. For example, with three candidates and one fifth of voters missing, the first sample size at which the benchmark is attainable is 29. The cutoffs at 28 and 29 are respectively
\[
     \frac{2541865828329}{12568559058029}>\frac15,
     \qquad
     \frac{2541865828329}{12718449830789}<\frac15.
\]
To verify these numbers, let $C(j,r,h)$ count words of length $r$ on $j$ letters with no count above $h$. Start with $C(0,r,h)=\mathbbm1_{\{r=0\}}$ and condition on the count of the last letter. This gives $C(j,r,h)=\sum_{s=0}^{\min(r,h)}\binom rs C(j-1,r-s,h)$. The expectation is $\sum_{h=0}^{n-1}(1-C(m,n,h)/m^n)$.
\clearpage

\Needspace{14\baselineskip}\section{A comparison at a tie for first}\label{s2}\markright{Integrating the pivots}
For \(n\ge2\) work on the positive support. Draw a uniformly random ordering of the names, independently of the votes. At a tie choose the highest name in this ordering. Keep the same ordering when adding a ballot to a sample of \(n-1\) votes. Write \[
 L_{ij}=\Pr(j\text{ wins before the addition and }i\text{ wins after a vote for }i),
 \qquad G_i=\sum_{j\ne i}L_{ij}
\] for distinct names. Differentiating on the final ballot of the independent sample gives \[
          \partial_{i-a} Q_i=n(G_i+L_{ai}),
\] where \(\partial_{i-a}\) transfers mass from \(a\) to \(i\). In fact differentiation sums the same contribution over each of the \(n\) ballot positions. Voting for \(i\) gains \(G_i\) relative to the shorter election, and voting for \(a\) costs \(L_{ai}\).

Let \(K_{ij}\) denote the probability on \(n-1\) ballots that \(i,j\) tie for first and \(j\) wins. By symmetry of the tie rule \(K_{ij}=K_{ji}\). Otherwise a change from \(j\) to \(i\) requires \(i\) to be one vote behind \(j\). Exchanging their counts shows that \[
        L_{ij}=K_{ij}+p_j J_{ij},\qquad J_{ij}=J_{ji}\ge0.
\] Indeed only the extra share factor \(p_j\) changes to \(p_i\). The priority probabilities in the two configurations agree.

Give \(i\) weight \(x\), all other names fixed weights \(w_j\), and write \(s=\sum_{j\ne i}w_j\), \(S=x+s\). The ballot probabilities are the weights divided by \(S\). For \(j\ne i\), differentiating the probabilities on the last draw gives \[
\begin{aligned}
 -\frac{S^2}{n}Q'_j(x)
    &=sL_{ij}+w_j G_j-\sum_{l\ne i,j}w_l L_{lj}\\
    &=sL_{ij}+w_jL_{ji}+\sum_{l\ne i,j}(w_j-w_l)K_{jl}.
\end{aligned}
\]

\subsection{Two relative probabilities}

Take two names \(i,a\) tied at the top and rescale so both have unit weight. Increase \(x\) from one toward infinity. Two comparisons apply along the path.

\begin{itemize}
\tightlist
\item
  \textbf{Common challenger.} The \hyperref[s10]{comparison of incumbents} shows that \(L_{ij}(x)/L_{ia}(x)\) is nonincreasing for any rival \(j\).
\item
  \textbf{Common incumbent.} The \hyperref[s9]{comparison of challengers} shows that \(L_{ji}(x)/L_{ai}(x)\) is nonincreasing.
\end{itemize}

The first comparison asks whom a vote for \(i\) can displace. The second asks who can displace \(i\). Both use two independent shorter samples in their proofs. The more delicate step in the first is to handle several tied winners in the two samples. It requires grouping terms with different winning counts.

\subsection{Integrating from the tie}

Set \(r_j=L_{ij}(1)/L_{ia}(1)\). At the tie \(L_{ai}=L_{ia}\) and \(w_j L_{ji}\le L_{ij}\) by the decomposition above, since \(w_j\le1\) and \(p_j=w_j p_i\). The two comparisons imply \[
 L_{ij}(x)\le r_j L_{ia}(x),\qquad w_j L_{ji}(x)\le r_j L_{ai}(x).
\] In the last-ballot identity, the sum of tie terms for \(a\) is nonnegative. For a set \(A\) of least popular rivals the aggregate sum of tie terms is nonpositive, since internal terms cancel. This includes a single smallest rival \(h\) and the set of all rivals. Hence \[
           -\sum_{j\in A}Q'_j(x)\le -Q'_a(x)\sum_{j\in A}r_j.
\] Integrate from one to infinity. Each rival's probability of winning tends to zero, so at the tie \[
       \sum_{j\in A}Q_j\le \frac{Q_a}{L_{ia}}\sum_{j\in A}L_{ij}.
\] For all rivals together, \(Q_i=Q_a\) and \(L_{ia}=L_{ai}\) give \(L_{ai}\le Q_a(G_i+L_{ai})\). For a smallest rival \(h\), \(L_{hi}\ge L_{ih}\ge(Q_h/Q_a)L_{ai}\). Thus, at a tie for first, \[
        L_{ai}-L_{hi}\le (Q_a-Q_h)(G_i+L_{ai}).
\] This is the estimate needed in the next section.

\Needspace{14\baselineskip}\section{Moving the comparison name up to a tie}\label{s3}\markright{Reaching a tie}
For \(n\ge2\) consider Plurality with uniform ties on an independent sample of size \(n\) from \(p\). Use \(Q_j\) for the probability of winning and \(L_{ij}\) for the chance that \(j\) wins on \(n-1\) votes and adding a vote for \(i\) changes the winner to \(i\). Keep the same random priority order. Work on the positive support. Write \(G_i=\sum_{j\ne i}L_{ij}\).

Choose three distinct names \(a,i,h\) with \(a\) a largest and \(h\) a smallest share. Consider \[
 s=\frac{L_{ai}-L_{hi}}{G_i+L_{ai}},\qquad
             F=Q_a-Q_h-s(1-Q_i+Q_a).
\] The denominator is positive by putting every vote on the pair \(a,i\) with counts as close as possible. The inequality \(F\ge0\) is precisely the \hyperref[s2]{test for a middle comparator}.

\textbf{Theorem 5 (Moving to a tie).} Increase the weight of \(i\) from its original weight to that of \(a\), keeping the weights of all other names fixed and renormalizing. Then \(s\) increases weakly and \(F\) decreases weakly. Thus it suffices to prove the test at \(p_i=p_a\). At such a tie the test reads \[
            n(L_{ai}-L_{hi})\le (Q_a-Q_h)\,\partial_{i-a} Q_i . \tag{1}
\]

The tie in (1) can include further names. The smallest share may also occur with any multiplicity. No other restriction on the shares is used.

\subsection{Proof}

The \hyperref[s9]{challenger comparison} shows that \(L_{hi}/L_{ai}\) decreases weakly. For every \(j\ne i,a\), the same comparison and its reversal show that \(L_{ij}/L_{ai}\) decreases weakly. The remaining ratio \(L_{ia}/L_{ai}\) also decreases weakly by the reversal comparison. All ratios are unchanged by normalizing the weights. Now \[
         s=\frac{1-L_{hi}/L_{ai}}{1+G_i/L_{ai}}
\] is weakly increasing since \(L_{hi}\le L_{ai}\) by exchanging the two challenger counts.

Write \(x\) for the variable weight of \(i\), \(S\) for the sum of the weights and \(\Delta_j=Q_j-Q_j^{\rm old}\), where the old probability uses \(n-1\) votes. Differentiate the homogeneous win polynomial in \(x\), then divide by \(S^n\) and account for the normalization. Conditioning one vote to be for \(i\) gives \[
 \frac Sn Q_j'=-\Delta_j-L_{ij}\quad(j\ne i),\qquad
 \frac Sn Q_i'=G_i-\Delta_i .
\] For \(j\ne l\) write \(L_{jl}=K_{jl}+p_l B_{jl}\) with symmetric nonnegative \(K,B\). Here \(K_{jl}\) counts ties between \(j,l\) at the top with weight equal to the reciprocal of the multiplicity. In the remaining term the challenger is one vote behind the incumbent. Swapping the counts changes the power on the incumbent by one, with the same priority factor. This gives symmetry after removing the indicated share. Therefore \[
  \Delta_j=\sum_{l\ne j}(p_j L_{jl}-p_l L_{lj})
          =\sum_{l\ne j}(p_j-p_l)K_{jl}.
\] Set \(u=p_a-p_i\ge0\). We have \[
 \Delta_h\le0,\qquad
 \Delta_i\ge-uG_i,\qquad
 \Delta_a+L_{ia}-L_{ai}\ge u(K_{ai}+B_{ai})\ge u L_{ai}.
\] Also \(L_{hi}\ge L_{ih}\) since \(p_i\ge p_h\).

Using \((1-s)L_{ai}=sG_i+L_{hi}\) to cancel terms gives \[
\begin{aligned}
 -\frac Sn [F'+s'(1-Q_i+Q_a)]
  &=(1-s)(\Delta_a+L_{ia}-L_{ai})+s\Delta_i-\Delta_h+L_{hi}-L_{ih}\\
  &\ge u[(1-s)L_{ai}-sG_i]=u L_{hi}\ge0 .
\end{aligned}
\] This proves monotonicity. At the endpoint \(Q_a=Q_i\) and \(\partial_{i-a}Q_i=n(G_i+L_{ai})\), proving the reduction.

\Needspace{14\baselineskip}\section{Where can the largest regret occur?}\label{s4}\markright{Worst comparisons}
\textbf{Reduction theorem.} Fix \(n\ge2\). Suppose that whenever \(a,i\) tie for the largest positive share and \(h\) has a smallest positive share, \[
         n(L_{ai}-L_{hi})\le (Q_a-Q_h)\partial_{i-a}Q_i .
\] The names are distinct. It suffices to make this assumption for all positive lotteries on at most \(m\) names. Then the cutoff inequality holds for every profile on \(m\) names. Below the cutoff every worst Plurality comparison has a unique leading comparator.

Here \(\partial_{i-a}\) transfers mass from \(a\) to \(i\). The pivot probabilities \(L\) refer to the first \(n-1\) ballots. Write \(G_i=\sum_{j\ne i}L_{ij}\). By \hyperref[s3]{raising the comparator to a tie}, for \(p_a\ge p_i\ge p_h>0\) with \(a\) largest and \(h\) smallest on the positive support, \[
 s=\frac{L_{ai}-L_{hi}}{G_i+L_{ai}}\ \le\
             \frac{Q_a-Q_h}{1-Q_i+Q_a}.
\] Only the values at the endpoints of this comparison use the hypothesis of the theorem.

\subsection{Moving a comparison while preserving the chance of winning}

Suppose \(p_a\ge p_i>p_h>0\). Then \(0\le s<1\). In the direction \[
               v=(1-s)e_a+s e_i-e_h
\] the derivative of \(Q_i\) vanishes. Indeed the two last-ballot identities are \(\partial_{i-a}Q_i=n(G_i+L_{ai})\) and \(\partial_{a-h}Q_i=n(L_{hi}-L_{ai})\). Every other name except \(a\) has nonpositive derivative. For a name outside the three this follows from exchanging the donor and recipient counts, since an added ballot for a larger rival is more likely to change its win to a loss. For \(h\) the derivative is strictly negative by \(\partial_{h-a}Q_h>0\). Therefore \[
 \partial_v(T-p_i)=Q_a-Q_h-s(1-Q_i+Q_a)
       +\sum_{j\ne a}(p_j-p_a)\partial_v Q_j>0.
\] Moving in the reverse direction within the face improves regret at every ambiguity level to first order. This excludes such a comparator at any global maximum. The same argument excludes a maximum under a constraint fixing \(Q_i\) exactly, since \(\partial_{i-a}Q_i>0\) gives a smooth level set with tangent direction \(v\) by the implicit function theorem.

\subsection{A bound at small winning probabilities}

Let \(q=Q_i\), \(u=1/m\), \(c_m=(m\mathbb E_{\rm unif}M-n)/(m-1)\), and \[
 g_i=\frac{p_i-T}{1-q}
     =p_i-\frac{\sum_{j\ne i}p_j Q_j}{1-q}
\] for \(q<1\). We claim that \[
     q\le u\quad\Longrightarrow\quad
                 (m-1)c_m g_i\le mq-1.                       \tag{1}
\] This bounds the margin over the selected rival conditional on losing.

For the comparison of faces use \(k c_{k+1}\ge(k-1)c_k\). In a uniform sample on \(k+1\) names ignore ballots for the last name. Conditional on \(r\) remaining ballots their expected maximum is at least \(r/n\) times the expected maximum on \(n\) uniform ballots on \(k\) names. Indeed subsample \(r\) ballots and count just the original winner. Now average over \(r\) and use \(\mathbb E r=nk/(k+1)\).

Maximize \((m-1)c_m g_i+1-mq\) on \(q\le u\), a compact set. If \(p_i=0\) then \(q=0\), \(T\ge1/(m-1)\) by ordering of win probabilities by share, and \(c_m\ge1\) by counting the votes agreeing with the first ballot. If \(p_i>0\) and only \(r<m\) shares are positive then \(r\ge2\) and \(q\le1/r\). Induction in the number of names gives \((r-1)c_r g_i\le rq-1\le0\) on the face, which implies the required bound by the comparison of faces.

In full support a leading share with \(q\le u\) requires uniformity, by strict ordering for unequal shares. The preceding direction excludes a comparator between two distinct stronger and weaker rivals. Thus it remains to treat a smallest share, including the two-name base case.

At a nonuniform profile such a share has \(q<u\). Transfer from a largest share \(a\) to \(i\), using a dot for the derivative. Then \(D=\dot q\le c_m\) by the \hyperref[s6]{minimum derivative bound}. All \(\dot Q_j\) outside \(a,i\) are nonnegative by the same count exchange. Write \(\bar p=\sum_{j\ne i}p_j Q_j/(1-q)\). We get \[
 (1-q)\dot{\bar p}=-Q_a+\sum_{j\ne i,a}(p_j-p_a)\dot Q_j
                    +(\bar p-p_a)D\le -Q_a .
\] As \(Q_a\ge(1-q)/(m-1)\), \(\dot g_i\ge m/(m-1)\). The derivative of the objective is nonnegative, and strictly positive unless all rivals have equal shares. In the last case integrate the same inequality to uniform shares, taking the average of the transfer directions from all rivals. This proves (1).

\subsection{Completing the reduction}

Multiplying (1) by \(1-q\) gives \[
             Q_i+c_m(T-p_i)-u\ge\frac{(1-mq)^2}{m(m-1)}
                         \qquad (q\le u).
\] A positive global maximum of excess at the cutoff would require \(q>u\) and hence \(p_i>T\). If the comparator did not lead, there would be a smaller positive rival and the direction above would contradict maximality. For \(n\ge5\) the \hyperref[s11]{leading-comparator theorem} rules out the remaining case. For \(2\le n\le4\) use the \hyperref[s5]{short-sample inequality}.

For clarity, when \(n\ge5\) the bound used from that theorem for top two shares \(a\ge b>0\) is \(\partial_{b-a}Q_b\ge c_m(1-Q_a+Q_b)\), strict at a nonuniform tie of the leaders. In direction \(e_a-e_b\) all outside win probabilities decrease weakly. Thus \(\dot Q_a\ge\partial_{b-a}Q_b\) and \[
 \dot E_a\le 1-Q_a+Q_b-(p_a-p_b+1/c_m)\partial_{b-a}Q_b<0
\] away from uniformity. The reverse direction is feasible even when \(a,b\) tie, and the maximum was over all comparisons. A unanimous profile causes no problem.

Below the cutoff the maximum is positive by a small lead from uniformity. All profiles with \(p_i\le T\) have nonpositive excess at both zero and the cutoff, hence throughout the interval by linearity. Thus \(p_i>T\). If any other name matched or exceeded \(p_i\), a smaller positive rival would exist and the same direction would contradict maximality. This proves uniqueness of the leading name at each worst comparison.

\Needspace{14\baselineskip}\section{At most four ballots}\label{s5}\markright{Small samples}
For \(1\le n\le4\) and \(p_i=\max_j p_j\), \[
             Q_i+c_m(T-p_i)\ge 1/m.
\] Here is a direct proof, including faces. Write \(u=1/m\), \(a=p_i\), \(S_2=\sum_j p_j^2\) and \(V=S_2-u=\sum_j(p_j-u)^2\). The case of one or two ballots has \(Q=p\), \(c_m=1\) and cutoff slack \(Q_i+c_m(T-p_i)-u=-c_m E_i|_{d=d_*}\) equal to \(V\).

With three or four ballots respectively, let \(F(t)=t\) or \(3t-2t^2\). Then \[
  Q_i=p_i+p_i\sum_j p_j[F(p_i)-F(p_j)],\qquad c_m=1+uF'(u).
\] For three ballots the correction to two is the last-ballot sum \(\sum_{j\ne i}(p_i-p_j)p_i p_j\). For four ballots add the corresponding correction with tie probabilities \(2p_i p_j(1-p_i-p_j)\) on three draws, since a tie for first must involve three distinct names. Differentiating at uniformity gives the displayed slope.

Since \(T\ge S_2\) by pairing the terms for each pair of names, \(a\ge S_2\), and \(Q_i-a\ge \lambda(a-S_2)\), where \(\lambda=a\) for three ballots and \(\lambda=a\max(1,3-4a)\) for four, we get \[
 Q_i+c_m(T-p_i)-u \ \ge\ V+(\lambda-(c_m-1))(a-S_2).
\] The bounds on the correction use \(3-2(p_i+p_j)\ge1\) for distinct names. Also \(\lambda\ge c_m-1-(a-u)\). For three ballots this follows from \(a\ge u\). For four ballots it is immediate if \(m=2\), or if \(a\ge3/5\) since \(u(3-4u)\le9/16\). Otherwise \(a+u<1\) and \[
      a(3-4a)-u(3-4u)=(a-u)(3-4(a+u))\ge-(a-u).
\] Consequently the cutoff slack is at least \(V-(a-u)^2\ge0\), proving the claim.

All other ingredients of the \hyperref[s4]{comparison argument} hold for \(n\ge2\). Indeed the restriction \(n\ge5\) there enters only through the leading comparison. For \(n=1\), the cutoff slack equals \(V\) for every name and at every profile. At \(0\le d<1\) a maximizing comparator for that case must be a leader because the coefficient of \(p_i\) is \(1-d>0\), and the minimizing rival sum of squares at fixed \(p_i\) has all rivals equal. Uniformity gives a strictly smaller value than a small positive lead, so the leading share is unique.

\Needspace{14\baselineskip}\section{The response at a smallest share}\label{s6}\markright{A smallest share}
Let \(Q_i\) be the probability of selecting \(i\) by Plurality on \(n\ge1\) independent ballots, with uniform tie breaking. For a probability vector \(p\) on \(m\ge2\) names, set \(T=p^\top Q\), and use \(\partial_{i-a}\) for differentiation in direction \(e_i-e_a\). Write \(\mathbf u\) for the uniform distribution, \(M\) for the largest count and \[
c_m=\frac{m\mathbb E_{\mathbf u} M-n}{m-1}.
\]

\textbf{Theorem 6 (Smallest share).} If \(i\) has a smallest share and \(a\) has a largest share, then \[
\partial_{i-a}Q_i(p)\le c_m .
\] The inequality is sharp at equal shares. It also holds with any other donor in place of \(a\).

\textbf{Consequence.} Consider the excess \(E_i=p_i-T-d(Q_i-1/m)\), with \(0\le d\le1/c_m\). At an interior nonuniform profile a smallest share cannot give a local maximum of this excess. Indeed moving votes from \(a\) to \(i\) weakly increases \(Q_j\) for every \(j\ne a\). For \(j\) outside the pair this follows by exchanging their counts on the first \(n-1\) ballots. Adding a ballot to the larger of two counts weakly hurts \(j\) more, and the orientation with the larger count at \(a\) has at least as much mass. The same argument proves the last sentence of the theorem. Thus \[
\partial_{i-a} E_i
=1+Q_a-Q_i+\sum_j (p_a-p_j)\partial_{i-a}Q_j-d\partial_{i-a} Q_i
\ge 1+Q_a-Q_i-dc_m>0.
\] The strict inequality uses \(Q_a>Q_i\) by swapping the two counts, with strictness already on unanimous samples.

\subsection{Proof}

Write \(D_a=\partial_{i-a}Q_i\). By continuity it suffices to work with \(p_i=b>0\). We prove \[
\partial_{\mathbf u-e_a} D_a\ge0
\] and then explain how to move tied leaders together. The direction \(\mathbf u-e_a\) distributes one unit from the largest share equally over all names.

Let \(X\) be the counts in \(n-1\) draws and let \(w_i(X)\) be the uniform tie weight for \(i\). Mixed derivatives commute because the winning probabilities are polynomials. Apply \(\partial_{\mathbf u-e_a}\) on the final ballot and \(\partial_{i-a}\) on the other \(n-1\) ballots. The latter likelihood score is \(W/b\), with \(\lambda=b/p_a\) and \(W=X_i-\lambda X_a\). This gives \[
\partial_{\mathbf u-e_a}D_a
=\frac{n}{mb}\mathbb E\left[W\left(\sum_l w_i(X+e_l)-m w_i(X+e_a)\right)\right].
\] Only two types of count vectors contribute. In each vector write \(r\) for its largest count, \(t\) for the number of leaders, and \(R\) for the names with count \(r-1\). Put \(v=|R|\) and \(B_a=(t+1)\mathbbm{1}_{\{X_a=r\}}+\mathbbm{1}_{\{a\in R\}}\).

\begin{itemize}
\tightlist
\item
  When \(i\) leads or ties, the bracket is \((m B_a-v)/(t(t+1))\). This follows by distinguishing a vote breaking a tie from one joining it.
\item
  When \(i\) is one behind, the bracket is \(1/(t+1)\).
\end{itemize}

In the second case exchange the counts of \(i\) and one leading name \(l\), splitting the contribution equally among the \(t\) choices. This produces a vector of the first type, keeping \(r,t,v\) unchanged. In the reverse direction \(l\) ranges over the runners in \(R\). The mass of the original vector is \(p_l/b\) times that of its image and its original \(W\) is \(W-1-\lambda\mathbbm{1}_{\{l=a\}}\). Thus, writing \(q_l=p_l/b\), the expression to average on first-type vectors, with weight \(1/(t(t+1))\), is \[
m B_a W+\sum_{l\in R}\left[(q_l-1)W-q_l-\mathbbm{1}_{\{l=a\}}\right]. \tag{1}
\]

When \(a\) is not tied for first, \(W\ge1\). Each summand is then at least \(-1-\mathbbm{1}_{\{l=a\}}\). When \(a\) ties, \(W=r(1-\lambda)\) and \(l\ne a\). The case \(r=0\) has no runners. Otherwise \(W\ge1-\lambda\) and, if \(W<1\), \((q_l-1)(1-W)\le (1/\lambda-1)\lambda=1-\lambda\le W\). Hence each summand is at least \(-1-W\) in the tie case. Together the estimates bound (1) below by \[
(m-1)\mathbbm{1}_{\{a\in R\}}-v+
\big[m(t+1)-v\big] W\mathbbm{1}_{\{X_a=r\}}. \tag{2}
\]

For every \(l\) outside \(i,a\), pair vectors having \(l\) in \(R\) and \(a\) outside \(R\) with their exchanges. When \(X_a<r-1\) the exchange has at least the original mass. When \(X_a=r\) the difference of masses is the original mass times \(1-p_l/p_a\le1-\lambda\le W\). The exchange preserves the condition that \(i\) leads and the weight \(1/(t(t+1))\). Summing over \(l\) shows that the weighted mean of \(v-(m-1)\mathbbm{1}_{\{a\in R\}}\) is at most that of \(v W\mathbbm{1}_{\{X_a=r\}}\). Since \(m(t+1)\ge2v\), (2) has nonnegative weighted mean. This proves the derivative assertion.

\subsection{Tied leaders}

For the set \(A\) of all largest shares at a nonuniform profile, use the direction \(\mathbf u-\mathbf u_A\), where \(\mathbf u_A\) is uniform on \(A\). All \(D_a\) with \(a\in A\) coincide along this path. The derivative of their average is given by the preceding expectation with \(W\) and the bracket averaged \textbf{separately} over \(a\in A\). This is at least the average of the diagonal derivatives. Indeed \(W\) decreases with \(X_a\) while the bracket increases with \(X_a\) for each fixed count vector. Their covariance over \(A\) is nonpositive.

Continue until another name joins the leaders, enlarge \(A\) and repeat. The order of the remaining shares is preserved, so \(i\) stays smallest. In at most \(m-1\) stages this reaches uniform shares. The common slope has never decreased. At uniform shares it equals \(c_m\) by the likelihood derivative \(m(X_i-X_a)\) on the full \(n\)-ballot sample, since \(X_i=M\) on a win and the other counts are exchangeable. This proves the theorem.

\Needspace{14\baselineskip}\section{Occupancy counts under upper bounds}\label{s7}\markright{Occupancy ratios}
For nonnegative integer capacities \(c_j\) on boxes with fixed positive draw probabilities \(r_j\) summing to one, put \[
        S(c,N)=\Pr(X_j\le c_j\text{ for all }j)
\] where \(X\) counts \(N\) independent draws. Suppress zero-probability boxes. Set \(S=0\) if any cap is negative.

Increasing one capacity by a unit has a multiplicative effect on \(S\) that is \textbf{decreasing} in all capacities and \textbf{increasing} in \(N\). Decreasing \(N\) by one has the same two properties. Throughout, weak comparisons suffice. To verify the assertions one can restrict to positive denominators.

Indeed the conditional distribution under the caps has weights proportional to \(\prod_j r_j^{X_j}/X_j!\) on the slice of total \(N\). The weight sequence for one box is log-concave with interval support. So are convolutions of these sequences, since their Toeplitz matrices have nonnegative minors of order two and multiplying the matrices preserves this by the minor expansion. For a specified box, its conditional count increases in likelihood ratio order with \(N\), by log-concavity of the convolution on the remaining boxes.

The ratio from increasing one cap equals the reciprocal of one minus the chance that this box is full under the increased caps. This proves the comparison in \(N\). Increasing a different cap tilts the count of the specified box downward. Indeed on the remaining boxes the multiplicative effect just proved increases with their total, which decreases with the specified count. This argument allows a new lowest count to enter the support. Increasing the same cap has decreasing effect by log-concavity of the partial sums of the unconstrained weights for the specified box, with the other caps fixed. These partial sums are again a convolution with an interval sequence.

Finally \(S(c,N+1)/S(c,N)\) is one minus the conditional expectation of the total draw probability of full boxes, by adding one draw. It decreases with \(N\), proving the remaining comparison. The comparison for lowering \(N\) as the caps change also follows by rearranging the first ratio inequality.

It follows by multiplying unit ratios that for any fixed nonnegative vector of increments \(v\) and nonnegative integer \(d\), \[
       \frac{S(c+v,N-d)}{S(c,N)}
\] is decreasing in \(c\) and increasing in \(N\) wherever defined.

\Needspace{14\baselineskip}\section{Splitting the counts of other names}\label{s8}\markright{Two samples}
Let \(F_{x,t}(j)\) equal one below \(x\), \(t\) at \(x\), and zero above \(x\), where \(t\in[0,1]\). For \(c\ge0\) define \[
 P_c(u;x,t;y,s)=\sum_{j=0}^c\binom cj
         F_{x,t}(j) F_{y,s}(c-j)u^j.
\] When \(x<y\), or \(x=y\) and \(t\le s\), this sequence is a nonnegative sum of interval indicators with centers at most \(c/2\). Indeed with \(x<y\) take independent random caps equal to \(x\) or \(x-1\), and \(y\) or \(y-1\), with probabilities \(t,s\) of the upper values. The first cap is never larger. Truncating the binomial coefficients to the permitted interval preserves the stated property by taking horizontal slices. For equal caps and \(c<2x\), the only asymmetry is at the two endpoints, where the lower index receives the larger weight. If \(c\ge2x\) there is at most a central term.

For any product of these polynomials, with total outside count \(C=\sum c\), the analogous property holds with centers at most \(C/2\), because convolution of two interval indicators is a symmetric unimodal sequence centered at the sum of their centers. In particular if \(r\ge C/2\), the coefficient at any integer from \(C-r\) through \(r\) is at least the one at \(r\).

We also use the following comparison in such products. At an index \(r\ge C/2\), improving a factor by adding mass at \(j\) at the cost of no more mass at \(h\le j\) is favorable if \(h+j\le c\), where \(c\) is that factor's total. Indeed \(r-j\le r-h\) and their sum is at least \(C-c\), so the coefficient of the remaining product at \(r-j\) is the larger one.

One further fact concerns \(x<y\) and \(t\ge s\). For any \(r\ge C/2\) the coefficient at \(r\) with parameters \((t,s)\) is at least that with \((s,t)\). Indeed, for \(c<x+y\) the difference of one factor adds \((t-s)\binom cx\) at \(x\) and subtracts \((t-s)\binom cy\) at \(c-y\). The gain is at least the loss since the indices are ordered with sum at most \(c\). Impossible terms vanish. For \(c\ge x+y\) the factors agree. Change one factor at a time, using the preceding comparison. This proves the priority comparison needed for the second inequality in (1) of Section 10.

\Needspace{14\baselineskip}\section{Two challengers to the same incumbent}\label{s9}\markright{Two challengers}
Fix the number \(n\ge2\) of ballots and any finite set of names. Write \(L_{ai}\) for the probability that on \(n-1\) independent ballots \(i\) wins and an additional ballot for \(a\) changes the winner to \(a\). Both elections use the same uniform random priority order. We work with the homogeneous polynomials, so weights need not sum to one.

\textbf{Theorem 7 (Two challengers).} For \(p_i>0\) and \(p_a\ge p_b>0\), the ratio \(L_{ai}/L_{bi}\) is nondecreasing in \(p_i\), with the other weights held fixed. Equivalently, the relative likelihood that the additional ballot for the more popular challenger changes the outcome increases as the incumbent becomes stronger, with the relative shares of all challengers fixed.

At a zero denominator use the cross-multiplied inequality, which extends by continuity. More precisely, conditional on an overturn, the count of the incumbent is larger in likelihood ratio order for the more popular challenger. If \(l_{ak}=[p_i^k]L_{ai}\), the sign certificate \[
                 l_{a,k+1}l_{bk}-l_{b,k+1}l_{ak}\ \ge\ 0
\] holds separately at every monomial of the weights outside \(i,a,b\). Even before summation, every coefficient at \(p_a^A p_b^B\) with \(A>B\) in that difference is nonnegative. The exponents compare two independent elections.

\subsection{Two samples}

The incumbent has \(k+1\) votes in the high row and \(k\) in the low row, with \(k\ge1\). Write \(s,t\) for its priority percentiles on the two rows, respectively. An opponent at the same count as the incumbent must have lower priority. Thus a challenger with the same count contributes \(s\) in the high row or \(t\) in the low row. One behind, it contributes \(1-s\) or \(1-t\), respectively. The two percentiles will be integrated independently on \([0,1]\).

Fix the list of outside exponents \(c\) and let \(C\) be their sum. Write \(P(j)\) for the outside weight at high-row total \(j\), summing over the splits of each exponent \(c\) using weights \[
             \binom cu F_{k+1,s}(u) F_{k,t}(c-u)
\] at high-row count \(u\). Here \(F_{h,r}\) is one below \(h\), \(r\) at \(h\), and zero above it. The \hyperref[s8]{split-count lemma} with the rows reversed gives \[
                 P(j')\ge P(j)\qquad (j\le j'\le C-j).                 \tag{1}
\] Take \(P=0\) off its support. We omit common positive factors, including factorials of the outside totals.

Let \(A>B\ge0\) be the combined exponents of \(a,b\). Put \[
  \alpha=2k+1-A,\qquad \beta=2k+1-B,\qquad N=n-1-3(k+1).
\] Write \(e,f\in\{0,1\}\) for the deficits of the two challengers in the high and low rows. In the positive product the four counts are

{
\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Row & Challenger & Other member of the pair \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
High & \(k+1-e\) for \(a\) & \(k+1-\beta+f\) for \(b\) \\
Low & \(k-f\) for \(b\) & \(k-\alpha+e\) for \(a\) \\
\end{longtable}
}

The negative product interchanges \(a,b\) and \(\alpha,\beta\). The high row has outside total \(N+\beta+e-f\) in the positive term and \(N+\alpha+e-f\) in the negative one. Thus \(C=2N+3+\alpha+\beta\). Divide each weight by the four count factorials. A negative count or an opponent count above the cap gives zero. An opponent at the cap gives the additional factor \(s\) or \(t\). A negative term requires \(0\le\alpha<\beta\le k+1\), so we use this range.

\subsubsection{Neither opponent at the cap}

For \(\alpha\ge2\) compare terms at the same \(e,f\). Their priority factors are identical. The high outside index in the positive term is higher by \(\beta-\alpha\) and the sum of the two indices is at most \(C\). The ratio of the positive factorial weight to the negative one is \[
 \frac{(k+1-\alpha+f)!(k-\beta+e)!}
      {(k+1-\beta+f)!(k-\alpha+e)!}\ge1
\] because \(1+f-e\ge0\). The positive counts are feasible whenever the negative ones are. Apply (1).

\subsubsection{One below the cap}

Suppose \(\alpha=1\). Use \(P_j=P(N+j)\). Divide by the reciprocal factorial product of the negative \(00\) term. Put \[
 r=\frac{k+1}{k+1-\beta},\qquad u=\frac{k}{k+1-\beta},\qquad
 v=\frac{k}{k+2-\beta},\qquad w=\frac{k}{k+1}.
\] If \(\beta=k+1\), multiply the table by \(k+1-\beta\) first and evaluate by cancellation. This uses the positive common scale with \((k+1-\beta)!\) in place of \((k-\beta)!\). The entries follow from the count table, including the extra factor for a tied opponent.

{
\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
\(ef\) & Positive & Negative \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(00\) & \(u s t P_\beta\) & \(s t P_1\) \\
\(10\) & \(r(1-s)t^2 P_{\beta+1}\) & \(r(1-s)t P_2\) \\
\(01\) & \(uv s(1-t) P_{\beta-1}\) & \(w s^2(1-t) P_0\) \\
\(11\) & \(rv(1-s)t(1-t) P_\beta\) & \(rw(1-s)s(1-t) P_1\) \\
\end{longtable}
}

When \(\beta\ge3\), each positive outside weight is at least \(P_2\) and every negative one is at most \(P_2\), by (1). With that common weight the difference has factor \[
  (u s+r t(1-s))(t+v(1-t))-(s+r(1-s))(t+w s(1-t)).
\] This is concave in \(t\) because \(v\ge1\). At \(t=1\) it is \((u-1)s\ge0\). At \(t=0\) use \(uv\ge rw\) and \(r\ge1\). When \(\beta=2\), \(v=1\) and \(P_3\ge P_2\ge P_1\ge P_0\). The two positive terms with \(e=1\) together cover the negative \(10\) term. The positive terms with \(e=0\) together are at least \(u s P_1\). The remaining negative terms are at most \(s[t+w(s+r(1-s))(1-t)]P_1\le u s P_1\).

\subsubsection{At the cap}

Suppose \(\alpha=0\). Only \(e=0\) survives on the positive side and only \(f=0\) on the negative side. For \(\beta\ge2\) divide by the negative \(00\) factorial weight as above, with the same cancellation convention. The difference is \[
       st\left[r t P_\beta+rv(1-t)P_{\beta-1}
                 -sP_0-r(1-s)P_1\right].
\] Each positive outside weight is at least both negative ones by (1). The sign follows from \(r,v\ge1\). For \(\beta=1\) there is one more opponent tie in each of the two terms with a deficit. Directly the difference becomes \[
              s^2 t^2\left(\frac{k+1}{k}P_1-P_0\right)\ge0 .
\]

This completes the coefficient argument before integration. Integrate both percentiles and use antisymmetry to obtain the sign for \(p_a\ge p_b\). With positive shares the feasible incumbent counts are an interval, identical for both challengers. Indeed the remaining \(n-1-2k+e\) ballots must fit in the other boxes of capacity \(k\) for at least one \(e\in\{0,1\}\). Consecutive likelihood ratio comparisons therefore imply all the others. Increasing \(p_i\) tilts by increasing powers of the count, giving the stated monotonicity. Zero outside shares follow by continuity.

\subsection{Reversing a pivot}

There is also a useful comparison with the roles reversed. For any two names \(b,i\), the ratio \(L_{bi}/L_{ib}\) is nondecreasing in \(p_i\) with other weights fixed. Consequently \textbf{\(L_{ai}/L_{ib}\) is nondecreasing in \(p_i\) whenever \(p_a\ge p_b\)}. This last ratio is exactly the pivot ratio in the three-name test.

Write \(x=p_i\), \(y=p_b\). We can assume all weights positive and there is at least one other name, by continuity. For the other names let \[
   f_k(r,t)=[z^r]\prod_{j\ne i,b}\left(
     \sum_{u<k}\frac{(p_j z)^u}{u!}+t\frac{(p_j z)^k}{k!}\right)
\] with the coefficient zero at negative \(r\). Put \(N=n-1-2k\) and \[
 C_k=\frac1{k!^2}\int_0^1 t f_k(N,t)\,dt,\qquad
 D_k=\frac1{k!(k-1)!}\int_0^1 (1-t) f_k(N+1,t)\,dt.
\] These are the two possibilities for a pivot with winning count \(k\ge1\). With \(H=\sum_k C_k(xy)^k\) and \(J=\sum_k D_k(xy)^{k-1}\) the ratio in question is \[
                    \frac{H+xJ}{H+yJ}.
\] We prove that \(xJ/H\) increases and \(J/H\) decreases with \(x\) whenever \(H>0\). The case \(H=0\) gives \(x/y\) directly.

It suffices to prove the following two comparisons. \[
        D_{k+1} C_k\ge D_k C_{k+1},\qquad
        D_{k+2} C_k\le D_{k+1} C_{k+1}.
\] The first orders the coefficients of \(xJ\) relative to \(H\) and the second orders those of \(J\) relative to \(H\). There are no skipped interior powers. Indeed the first admissible \(k\) for \(D_k\) is either the first for \(C_k\) or one larger, since the extra residual ballot has to fit under the caps. The last admissible \(k\) for \(D_k\) is either the last for \(C_k\) or one larger. These statements concern the nonempty sequences, and \(J=0\) is immediate.

We use the \hyperref[s7]{capacity ratio lemma} for deterministic caps. It applies also to the coefficient weights in \(f\), since they are proportional to \(S(c,r)p_o^r/r!\), where \(p_o\) is the sum of the other weights. The ratio for reducing \(r\) by a fixed amount still increases with \(r\). The polynomial \(f_k(r,t)\) averages these coefficient weights with independent caps \(k\) or \(k-1\), of respective probabilities \(t,1-t\).

For the second comparison the step \(D_{k+1}\to D_{k+2}\) starts with caps at least those of \(C_k\to C_{k+1}\) and one fewer outside ballot. Both steps raise every cap by one and reduce the total by two. The comparison holds for every two choices of caps, using the same high-cap subset at the two ends of each step. The factorial ratio \(1/((k+1)(k+2))\) for the first step is at most \(1/(k+1)^2\) for the second. Integration proves the sign.

For the first comparison, the multiplier \(1/(k(k+1))\) for the \(D\) step is at least \(1/(k+1)^2\). First use density factor \(1-t\) for \emph{both} steps. The ratio for raising the caps from level \(k\) to \(k+1\) and decreasing the outside total by two increases with the starting total. Indeed the one-ballot increase from \(N-2\) to \(N-1\) at level \(k+1\) has a weakly larger multiplier than that from \(N\) to \(N+1\) at level \(k\), separately for any two cap choices, by the ratio lemma. Integrate.

It remains to change \(1-t\) to \(t\) on the \(C\) step only. This decreases its ratio, since \[
                 \frac{f_{k+1}(N-2,t)}{f_k(N,t)}
\] decreases in \(t\). To see this let the high-cap probabilities vary separately by name. The logarithmic derivative in one probability \(t_j\) is \((R-1)/(1-t_j+t_j R)\), where \(R\) is the ratio of coefficients with that cap high and low, averaging over the other caps. The ratio \(R\) is smaller in the numerator than in the denominator, by the ratio lemma for raising one cap. Indeed the comparison holds for every pair of choices of the other caps, before averaging the cross products. The argument includes vanishing low-cap weights by taking limits. Thus the displayed ratio decreases along the diagonal of common probabilities. Integrating with the increased relative weight \(t/(1-t)\) proves the first comparison. All the step comparisons may equivalently be cross-multiplied, with a zero outer weight harmless.

Dividing numerator and denominator by \(H\) now proves the reversal assertion. Multiplication by the ratio from the first theorem gives the last claim.

\Needspace{14\baselineskip}\section{Two incumbents facing the same challenger}\label{s10}\markright{Two incumbents}
Let \(N\ge1\) ballots be independent and let \(L_{ia}\) denote the probability that \(a\) wins but would lose to \(i\) on adding one vote for \(i\). Break ties by a common random priority order. We may omit the normalizing denominator and work with the polynomials in the ballot weights.

\textbf{Theorem 8 (Two incumbents).} If \(w_i\ge w_a\ge w_b>0\), then \(L_{ia}/L_{ib}\) is nondecreasing in \(w_i\) with all other weights held fixed. No bound on the weights of the other names is required.

Here and throughout set \(w_a=1\), \(w_i=x\ge1\) and \(w_b=b\le1\). The \hyperref[s9]{two-challenger theorem} addresses the opposite comparison, holding the incumbent fixed.

\subsection{Counting a pivot}

A row records an overturn of \(a\) by \(i\). Its three counts in order \(a,i,b\) are \[
             k,\qquad k-e,\qquad k-g,
\] where \(k\ge1\), \(e=0,1\) and \(0\le g\le k\). Write \(s\) for the priority percentile of \(a\). The weight with the common \(N!\) suppressed is \[
       \frac{(k)_g k^e}{k!^3}\,x^{k-e} b^{k-g}
       s^{1-e+\mathbbm{1}_{\{g=0\}}}(1-s)^e F_k(N-3k+e+g,s),
\] integrated over \(0\le s\le1\). The notation \((k)_g\) is the falling factorial, zero for \(g>k\). Here \[
 F_k(r,s)=[z^r]\prod_{j\ne i,a,b}
     \left(\sum_{u=0}^{k-1}\frac{(w_jz)^u}{u!}
                      +s\frac{(w_jz)^k}{k!}\right).
\] A negative index gives zero. The factor \(1-s\) applies when the challenger is one vote behind and must outrank the incumbent. Exchanging the incumbent and the third name multiplies the row by \(b^g\).

Thus \(L_{ib}/L_{ia}\) is the mean of \(b^g\) over the rows. Since \(x\) tilts by the count \(k-e\), the sign required is nonnegativity of the covariance of \(k-e\) and \(-b^g\). Expand using two rows with incumbent counts \(k\ge l\ge1\), challenger deficits \(e,f\) and priority parameters \(s,t\). Write \(h=k-l\). The covariance multiplier on the product of their weights is \[
                    (h+f-e)(b^{g_{\rm low}}-b^{g_{\rm high}}).
\] When \(h=0\) we need only \(e=0,f=1\), counting each pair once. When \(h>0\) all four choices occur.

\subsection{Two properties of the outside counts}

For a total \(C\) of outside ballots across both rows put \[
             P(j;s,t)=F_k(j,s)F_l(C-j,t).
\] For \(k>l\) the \hyperref[s8]{split-count lemma} and its priority comparison imply \[
\begin{aligned}
 P(j';s,t)&\ge P(j;s,t) &&(j\le j'\le C-j),\\
 P(j;t,s)&\ge P(j;s,t) &&(j\le C/2,\ s\ge t).
\end{aligned}                                                    \tag{1}
\] Indeed fix the combined powers of every outside name and index the splits by the count in the row with the larger cap. Apply the lemma with rows reversed, then sum the resulting inequalities. Raising \(k\) to any larger integer allows us to replace the old high priority parameter \(s\) by one in a lower bound.

For equal caps write \(F_r(s)=F_l(r,s)\) and define \[
        A_r=\int_0^1 s F_r(s)\,ds,\qquad B_r=\int_0^1(1-s)F_r(s)\,ds .
\] We will use \[
                    A_{r+d} B_{r+1}\ge A_r B_{r+d+1}
                           \quad(d\ge0).                        \tag{2}
\] For \(0<s<1\) the sequence of coefficients is log concave by convolution. If the right hand side is positive all intermediate indices are in the support. Let \(H_j=F_j/F_{j-1}\). Then \(H_j\) increases weakly in \(s\) and \(0\le s H'_j/H_j\le1\). In fact this logarithmic derivative is the increment in the mean number of boxes at the cap, as the total increases by one. Each individual count increases in stochastic order, since the remaining coefficients are log concave and hence the likelihood ratio in the individual count increases. The increase in the probability of attaining the cap is between zero and the increase in that box's mean. Sum over boxes.

The density proportional to \(s F_{j-1}\) therefore dominates the density proportional to \((1-s)F_j\) in likelihood ratio order, since \(s/((1-s)H_j)\) is increasing. Comparing the means of \(H_j\) and using \(H_j\ge H_{j+1}\) gives \(A_j/A_{j-1}\ge B_{j+1}/B_j\). Multiply these inequalities to obtain (2).

\subsection{Which terms need comparison}

Take two distinct gaps \(g>w\ge0\). In the positive orientation the high row has gap \(g\) and the low row gap \(w\). Subtract the opposite orientation. The common weight apart from priorities, factorials and the count difference is \[
             x^{k+l-e-f} b^{k+l-g}(1-b^{g-w}).
\] Put \(r=N-3k\). The outside indices in the high row are \(r+e+g\) and \(r+e+w\) respectively. When \(h>0\), the first lies between the second and its reflection about \(C/2\) since the sum of the indices is \(C-3h+e-f\). Also \((k)_g(l)_w\ge(k)_w(l)_g\). If \(w\ge1\) there is no priority difference and (1) proves nonnegativity. For \(h=0\) and \(w\ge1\) use (2) starting at \(r+w\).

For \(w=0\) and \(e=f\) the extra priority factors in the positive and negative orientations are \(t\) and \(s\) respectively. Use (1) to reduce both to the smaller outside weight, then pair \((s,t)\) and \((t,s)\) using the second part of (1). This proves nonnegativity.

The only remaining comparisons have \(w=0\) and \(e+f=1\). We will also use part of the positive contributions just proved for \(w=1\), \(e=f=1\).

\subsection{Grouping the terms}

Hold \(l\) and \(C\) fixed. Put \(k=l+h\), \(r=N-3k\) and \[
 g=C-2N+3(k+l)-1,\qquad R=r+g .
\] Here \(R\) is independent of \(h\). Retain every integer \(h\ge0\) with \(1\le g\le k\). This is an interval. Increasing \(h\) by one increases \(k\) by one, so \(r\) falls by three and \(g\) rises by three. This preserves the outside total and the index \(R\). In this interval the \(w=0,\ e+f=1\) terms have the common factor \[
    Z_h=\frac{(k)_g}{k!^3 l!^3}\ x^{k+l-1} b^{k+l-g}(1-b^g).
\] Write \[
  a=(h+1)l,\quad c=\max(0,h-1)k,\quad \rho=\frac{(l)_g}{(k)_g},
  \qquad W_h=\frac16\int_0^1 (1-t)P(r;1,t)\,dt .
\] Let \(M_h\) be the largest \(W_j\) through index \(h\), zero before the first index. Define \[
 \begin{aligned}
   D_h&=\rho(a-c)_+,\qquad C_h=(1-\rho)(a+2c),\\
   U_h&=\frac{3(h+1)l^2}{k+1}
        \left(1-\frac{(l-1)_g}{(k)_g}\right).
 \end{aligned}
\] We will show that the terms at \(h\) together with one reserved comparison at \(h+1\) contribute at least \[
          Z_h\big[(U_h-D_h) M_h+C_h M_{h-1}\big].            \tag{3}
\]

\subsubsection{The mixed deficits}

With \(P_j=P(j;s,t)\) and the factor \(Z_h\) suppressed, the mixed terms are the integral on the unit square of \[
 a\big[st(1-t)P_R-\rho s^2(1-t)P_r\big]
 +c\big[(1-s)t^2 P_{R+1}-\rho st(1-s)P_{r+1}\big].        \tag{4}
\] For \(h=0\), only the first bracket is present and \(\rho=1\). The positive integral is \(A_{r+g}\int t(1-t)F_{r+1}(t)\,dt\). The mean of \(t\) under the latter weight \((1-t)F_{r+1}(t)\) is at least \(1/3\), since \(F_{r+1}\) is increasing. Using (2) gives a lower bound \(A_r B_{r+g+1}/3\). Thus the possible loss divided by \(a\) is at most \[
  B_{r+g+1}\int_0^1 (s^2-s/3)F_r(s)\,ds
        \le B_{r+g+1} F_r(1)/6 = W_h .
\] The inequality holds on each monomial \(s^p\) by \(1/(p+3)-1/[3(p+2)]\le1/6\).

Now take \(h\ge1\). Split each positive term in (4) in proportions \(\rho,1-\rho\). For the part with factor \(\rho\), use \(P_R,P_{R+1}\ge P_{r+1}\ge P_r\) from (1), since \(C-2r=3h+g+1\). Replacing all weights by \(P_{r+1}\) and retaining the gain from the \(P_r\) term gives, after removing \(\rho\), \[
 (t-s)[a s(1-t)+c t(1-s)]P_{r+1}
             +a s^2(1-t)(P_{r+1}-P_r).
\] On the triangle \(s>t\) add the reflected integrand. By (1) the reflected first term uses at least the same outside weight. The resulting sum is at least \[
 -(a-c)_+(s-t)^2P_{r+1}+a s^2(1-t)(P_{r+1}-P_r)
                   \ge -(a-c)_+(s-t)^2P_r .
\] Here \(s^2(1-t)\ge(s-t)^2\). The integral of \((s-t)^2P_r\) on the triangle is at most \[
 \frac13\int_0^1(1-t)^3P(r;1,t)\,dt\le W_h ,
\] by monotonicity of \(P(r;1,t)\) in \(t\). This bounds the loss by \(D_h W_h\).

For the remaining positive terms fix any earlier index \(j<h\), with \(r_j=N-3(l+j)\). Since \(r_j\le R\le R+1\le C-r_j\), (1) and raising the high cap give \[
 \min(P_R,P_{R+1})\ \ge\ F_{l+j}(r_j,1)F_l(C-r_j,t)=:G_j(t).
\] The integrals of \(st(1-t)G_j(t)\) and \((1-s)t^2 G_j(t)\) are at least \(W_j\) and \(2W_j\), respectively. This follows by integrating in \(s\) and using that \(G_j\) is increasing, so the ratios to \(\int(1-t)G_j(t)\,dt\) are at least their values for constant \(G_j\). Taking the largest bound gives \(C_hM_{h-1}\).

\subsubsection{One further pair of gaps}

Reserve the comparison with incumbent counts \(k+1,l\), deficits both one and gaps \(g+1,1\). These terms have smaller gap one and two unit deficits, so they are disjoint from the unresolved zero-gap terms. The two incumbent counts recover \(k,l\), and the larger gap recovers \(g\), hence also \(h\) and \(C\). Each reservation is therefore used only once. Their power factor is exactly the same as in \(Z_h\). The positive factorial multiplier including the challenger count difference, divided by the factorial part of \(Z_h\), is \[
      (h+1)\frac{(k+1)l(k+1)_{g+1}(l)_1}{(k+1)^3(k)_g}
                         =\frac{(h+1)l^2}{k+1}.
\] The opposite orientation has the relative factor \((l-1)_g/(k)_g\). Its outside weight is no larger by (1). In the positive orientation the outside weight is \(F_{k+1}(R-1,s) F_l(C-R+1,t)\). This dominates \(G_j(t)\) for \emph{every} \(j\le h\), since \(r_j\le R-1\le C-r_j\) and the high cap has increased. The integral against \((1-s)(1-t)\) is thus at least \(3M_h\). This proves the \(U_h M_h\) contribution and completes (3).

\subsection{Summing the bounds}

Let \[
  J_h=\frac{2h l^2}{k+1},\qquad T_h=\frac{(k-g)(k-g-1)}{(k+1)^2}.
\] There is a next term precisely when \(T_h>0\), and then \(Z_{h+1}\ge T_h Z_h\), since \(x\ge1\) and \(b\le1\). We use the elementary inequality \[
         U_h-D_h+T_h(J_{h+1}+C_{h+1})\ge J_h.              \tag{5}
\] The product involving the next term is interpreted as zero at the last index.

Indeed the sum of (3) from \(h\) through the last term is at least \[
               Z_h(J_h M_h+C_h M_{h-1}).
\] Prove this by descending induction, using \(M_{h+1}\ge M_h\) in the bound on the next sum and then (5). All other comparisons are nonnegative, giving the required covariance sign. Rows outside the possible range of counts have zero weight, so only finitely many groups are needed. This proves the theorem once (5) is checked.

\subsubsection{Arithmetic for (5)}

For \(g>l\) the claim follows from \(D_h=0\) and \(U_h\ge J_h\). Take \(1\le g\le l\). If a next index exists, its gap is \(g+3\), and \[
   C_{h+1}\ge\frac{g+3}{k+1}(3h+2)l .
\] This uses \((l)_{g+3}/(k+1)_{g+3}\le 1-(g+3)/(k+1)\), by dropping all but one unit of the difference in the starting values. For \(h=0\) we have \(D_h=l,\ U_h=3lg/(l+1)\). For \(h\ge1\) put \(q=1-g/k\). Then \[
   D_h\le 2l q,\qquad U_h\ge 3(h+1)l^2(1-q^2)/(k+1).
\] Indeed \((l)_g/(k)_g\le q\) and \((l-1)_g/(k)_g\le q^2\) by the same cancellation, retaining one and two units respectively. For \((h,g,l)=(1,1,1)\) use the exact \(U_h\) instead.

For clarity the remaining polynomial check is specified in full. Multiply the lower bound on the left minus the right of (5) by \(k^2(k+1)^3(k+2)/l\). Put \[
 \begin{aligned}
 A&=3(h+1)l[k^2-(k-g)^2],\quad B=2k(k-g) &&(h>0),\\
 A&=3lkg,\quad B=k^2 &&(h=0).
 \end{aligned}
\] At the exceptional triple replace \(A\) by \(3(h+1)lk^2\). The polynomial is \[
\begin{aligned}
 &(A-2hlk^2-B(k+1))(k+1)^2(k+2)\\
 &\quad +k^2(k-g)(k-g-1)\big[2(h+1)l(k+1)+(g+3)(3h+2)(k+2)\big].
\end{aligned}
\] All coefficients are nonnegative in the indicated nonnegative variables \(u,v,w\) after each substitution below. The short expansion (\texttt{incumbents.py}) uses only integer addition and multiplication.

{
\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
\(h\) & \(g\) & \(l\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0\) & \(1\) & \(1\) \\
\(0\) & \(1\) & \(2+w\) \\
\(0\) & \(2+v\) & \(2+v+w\) \\
\(1\) & \(1\) & \(1\) \\
\(1+u\) & \(1+v\) & \(2+v+w\) \\
\(2+u\) & \(1+v\) & \(1+v+w\) \\
\(1+u\) & \(2+v\) & \(2+v+w\) \\
\end{longtable}
}

These cases cover all the required integers, completing (5).

\Needspace{14\baselineskip}\section{The response of the second candidate}\label{s11}\markright{Two leading shares}
Let \(a\ge b>0\) be the top two shares and also denote their names by \(a,b\). Let \(A,B\) be their respective Plurality probabilities from \(n\) independent observations with uniform ties. Write \(D=\partial_{b-a} B\) for the response to a transfer from the first name to the second. The other shares are at most \(b\).

\textbf{Concentration lemma.} Holding the two leading shares fixed, the ratio \[
                 \frac{D}{1-A+B}
\] is minimized by giving as many other candidates as possible share \(b\), then giving all the remaining mass to one candidate. Extra zero shares have no effect. This holds at every sample size and includes \(a=b\).

\textbf{Proof.} Concentrate two of the other shares, keeping their sum fixed and neither larger than \(b\). Conditional on the counts of all names outside this pair, its total count is fixed. Given that total, the chance of a win by \(b\) can only decrease. Indeed, as the absolute count difference in the pair increases, the weight of a win by \(b\) is nonincreasing. This remains true at the central tie. The chance of a symmetric central interval of a binomial count decreases with distance of its parameter from \(1/2\). For example differentiating and telescoping the probabilities of \(j\) through \(N-j\) gives \(N\) times the difference of the probabilities of \(j-1\) and \(N-j\) for \(N-1\) trials. This is nonpositive above \(1/2\).

The likelihood formula for \(D\) multiplies the weight of a win by \(b\) by \(X_b/b-X_a/a\). This multiplier is fixed under the conditioning and nonnegative whenever \(b\) can win. Thus \(D\) can only decrease. Also \(A-B\) can only decrease. Pair the two possible orders of \(X_a,X_b\). Equal counts give zero. Otherwise the chance of winning with the larger count can only decrease and the orientation giving that count to \(a\) has greater or equal probability. Thus the numerator decreases weakly and the positive denominator increases weakly. Iterating gives the lemma.

\textbf{Finite comparison lemma.}\label{finite}
For \(5\le n\le100\) the uniform slopes decrease strictly with field size. For these same ballot counts the derivative bound below holds for a leader, equal positive rivals and one further weight between zero and the rival weight, with strictness at a nonuniform tie. The integer certificates at the end of this section prove these statements for every field size without using Sections~\ref{s12}--\ref{s18}.

\subsection{Application to the cutoff}

\textbf{Theorem 9 (Leading comparison).} For every \(n\ge5\), \(m\ge2\), and any top two positive shares, the derivative satisfies \[
                      D\ge c_m(1-A+B).
\] Equality holds at uniformity. At a tie between the largest shares the inequality is strict unless all \(m\) shares agree. To see sharpness, at uniformity the likelihood derivative is \(m\mathbb E[(X_b-X_a)\mathbbm{1}_{\{b\text{ wins}\}}]=c_m\) by symmetry.

Write \(c_m=(m\mathbb E_{\rm uniform} M-n)/(m-1)\) for a field of \(m\) names. Consider the following tests for a given \(n\).

\begin{itemize}
\tightlist
\item
  \(c_k>c_{k+1}\) for every \(k\ge2\).
\item
  For the weights \((x,1,\dots,1)\) on \(k\) names, \(x\ge1\), require \[
                     D\ge c_k(1-A+B).
  \]
\item
  After appending a single weight \(z\in[0,1]\) and renormalizing, require \[
                     D\ge c_{k+1}(1-A+B).
  \] In this last comparison require strict inequality at \(x=1\), \(z<1\). In both tests derivatives refer to the normalized shares.
\end{itemize}

The three tests follow respectively from \hyperref[s15]{field monotonicity}, the \hyperref[s12]{single-leader argument} and the \hyperref[s13]{lead reduction} together with the \hyperref[s14]{tied comparison}. These tests imply \(D\ge c_m(1-A+B)\) at every profile, strictly at nonuniform profiles with tied leaders. Indeed use the lemma and discard zero shares. If the concentrated profile with tied leaders is uniform on the full set, so was the original.

\subsection{Simultaneous integer certificates}

The program (\texttt{packed.py}) uses only occupancy counts. Here is the construction. Put \(S=x+k-1+z\) and \(R=k-1\). Let \(Q,M,F\) be the unnormalized count polynomials of \(B\), the first moment \(\mathbb E[X_b\mathbbm{1}_{\{b\text{ wins}\}}]\), and the winning probability of the last name. They include a common multiplier \(S^n\operatorname{lcm}(1,\ldots,n)\). With this same scale, the two sides to compare are \[
                 S(M-Q_x),\qquad c_{k+1}(kQ+F).
\] Indeed the likelihood score is \(S(X_b-X_a/x)\), and the \(R\) unit names are interchangeable. For the \(k\)-name comparison set \(z=0\) and use \(c_k\) instead.

For the coefficient at \(x^i z^j\), choose the slots of the two special names, leaving \(s=n-i-j\) draws on \(R\) unit names. Write \(h=\max(i,j)\) and let \(u\) count the special names attaining \(h\). Use the integer \(C(R,s,h)\) counting words with maximum at most \(h\), obtained by conditioning on the count of a specified letter as in \texttt{leaders.py}. The unit names win outright on \(R^s-C(R,s,h)\) words. At maximum \(h>0\) with \(t\) ties among them their joint win weight is \(t/(u+t)\), on \[
  \binom Rt\frac{s!}{(h!)^t(s-ht)!}C(R-t,s-ht,h-1)
\] words. Divide their total weight by \(R\) to get a single name's weight. Its moment follows by multiplying by \(h\) and adding the sum of excesses of the maximum over \(h\), also divided by \(R\). If \(j\ge i\) the residual receives \(1/u\) of the weight left over.

Clear the denominator of the uniform slope by multiplying by \((k+1)^{n-1}\) or \(k^{n-1}\). This gives a polynomial in \(k\) of degree at most \(2n\). Indeed word counts using \(r\) different unit names have a factor \((R)_r\), a falling factorial, and specifying one particular winner reduces the degree by one. The scaled slope has degree at most \(n-1\) by the uniform word count. The field comparison after clearing denominators has degree at most \(2n-2\).

Expand at \(x=1\) in powers of \(x-1\). For each coefficient take all prefixes in increasing powers of \(z\), including the complete sum. For each of these polynomials and the separate field comparison take forward differences in \(k\) starting at \(2\). Nonnegativity of each first entry proves nonnegativity for all integral \(k\ge2\) by Newton interpolation. The last difference beyond the degree bound must vanish. Prefix signs prove the result for \(0\le z\le1\) by summation by parts. For strictness at \(x=1\), the constant in \(z\) is strictly positive by the strict field comparison, since with \(z=0\) we have \(D=c_k\) at the uniform profile on \(k\) names. The multiplier of that prefix is \(1-z\). The field comparison itself has strictly positive zeroth entry.

Run \texttt{python3\ packed.py\ 5\ 100} with Python 3.11 or newer. The record gives the sample size and the number of nonzero entries of the two sets of coefficient differences combined. These are polynomially many arithmetic operations per sample size, uniformly in the number of candidates. The case of four observations needs separate treatment since \(c_3>c_2\) then.

\Needspace{14\baselineskip}\section{One leader against equal rivals}\label{s12}\markright{Equal rivals}
Fix \(m\ge2\) names and \(n\ge1\) independent ballots. Give name \(a\) weight \(x\ge1\) and the other \(m-1\) names unit weight. Divide by \(S=x+m-1\) for the ballot law. Write \(A,B\) for the Plurality winning probabilities of \(a\) and a particular rival \(b\), with uniform ties, and \(D=\partial_{b-a} B\) for the derivative transferring probability mass from \(a\) to \(b\). Put \(c=(m\mathbb E_{\mathrm{unif}}M-n)/(m-1)\) with \(M\) the largest count.

\textbf{Theorem 10 (Equal rivals).} At every field size and sample size, \[
      \frac{D}{1-A+B}\ \ge\ \frac{x+m-1}{m}\,c .
\] This proves the first profile inequality in the \hyperref[s11]{packing reduction}, including an extra factor at a strict lead. The \hyperref[s15]{field-size comparison} and the \hyperref[s13]{profile with one smaller rival} are treated separately.

\subsection{Forcing a block of votes}

Take a uniform ballot sample on all the names. Fix \(t\in\{0,\ldots,n\}\) and force its first \(t\) votes to be for \(a\), leaving the other votes independent uniform. Conditional on \(a\) losing, count the winning margin over \(a\) \textbf{after subtracting those \(t\) votes from the score of \(a\)}, keeping the original winner and priority. Its conditional expectation is at least \(c\) whenever the conditioning event has positive probability. In other words, conditional on overcoming the guaranteed \(t\) votes, the eventual winner has beaten \(a\) on the ordinary votes by at least the uniform expected margin against a random loser.

For the proof, use the original unforced uniform counts \(X_j\), with \(S_t=\sum_j (X_j)_t\) and \((v)_t\) the falling factorial. Write \(W\) for the winner. Forcing the votes to be for \(a\) weights the count law by \((X_a)_t\), up to normalization. By symmetry the desired claim is the nonnegativity of \[
   \mathbb E \sum_{j\ne W}(X_j)_t(M-X_j+t-c).
\] If \(t\ge c\) every term is nonnegative. Otherwise the expression equals \[
 \mathbb E[(M-c) S_t-S_{t+1}+(c-t)(M)_t]
 =\operatorname{Cov}(M,S_t)
       +(c-t)\mathbb E[(M)_t-S_t/m].
\] Indeed \(\mathbb E S_{t+1}=(n-t)\mathbb E S_t/m\) and \(\mathbb E M=(n+(m-1)c)/m\). The last expectation is nonnegative.

For the covariance, weighting by \(S_t\) corresponds to forcing \(t\) specified votes to agree on a uniformly chosen name. The expected maximum cannot decrease. Fix any allocation of the first \(t\) votes and average over the remaining uniform counts. The expected maximum is now a convex symmetric function of the fixed allocation. Its value at every vertex of the allocation simplex is the same, so every allocation has value at most that common value. This includes the original random allocation after averaging. The case \(t=0\) is immediate. This proves the covariance inequality.

\subsection{From forced ballots to the derivative}

Write \(Q(x)\) for the unnormalized count polynomial of winning at \(b\), and \(M_b(x)\) for the same polynomial with the winning count inserted. Then \[
    B=Q(x)/S^n,\qquad D=S^{1-n}\big(M_b(x)-Q'(x)\big).
\] The derivative formula follows from the likelihood score at weights \(1,x\) for \(b,a\). In the expansion at \(x=1\), the coefficient of \((x-1)^t\) in \(M_b-Q'-cQ\) is \[
    \frac{m^n}{t!}\mathbb E[(X_a)_t\mathbbm{1}_{\{W=b\}}
                    (M-X_a+t-c)] .
\] This is nonnegative by the forced-block comparison since all winners other than \(a\) are exchangeable. Thus \(D\ge S c B\). The denominator is \(mB\) by symmetry. This proves the theorem.

\Needspace{14\baselineskip}\section{Removing the size of the lead}\label{s13}\markright{Forced ballots}
Use the \hyperref[s11]{packing reduction}. There are \(k\ge2\) regular names of weight one, including \(a,b\), and one additional name of weight \(z\in[0,1]\). Write \(m=k+1\) and \(S=k+z\). After increasing the weight of \(a\) to \(x\ge1\), normalize by \(S+x-1\). Denote by \(A,B,F\) the Plurality probabilities of \(a,b\) and the additional name. Let \(D=\partial_{b-a} B\) be the derivative transferring probability mass from \(a\) to \(b\). Use the uniform \hyperref[s15]{slope} \(c_m(n)\) at \(n\) ballots.

\textbf{Theorem 11 (Reduction to a tie).} To prove \(D\ge c_m(n)(1-A+B)\) for all \(n\ge5\) in this family it suffices to prove \[
                   D\ge c_m(n) \quad\text{at }x=1.               \tag{1}
\] More precisely, for \(n\ge101\) use (1) only at ballot counts \(n-\lfloor\sqrt n\rfloor,\ldots,n\). At \(n=101\), for example, the interval starts at 91. The \hyperref[s11]{finite comparison lemma} supplies every required instance at 100 ballots or fewer. Thus the two continuous parameters in the packing test reduce to just the weight \(z\) of the additional name. Strictness at a tie, if needed, is part of the remaining one-variable test.

\subsection{Forcing ballots for a leader}

Select a ballot for \(a\) with probability \(\pi=(x-1)/(S+x-1)\) and otherwise draw from the original weights with \(x=1\). Let \(t\) denote the number of forced ballots, \(r=n-t\) the remaining number and \(C=r c_m(n)/n\). Write \(A_t,B_t,F_t\) for conditional win probabilities at this \(t\) in the mixture. Keep the same priority throughout. Write \(\Delta=X_b-X_a\) for the count difference on the \(r\) ordinary ballots. We will prove \[
 S\mathbb E[\Delta\mathbbm{1}_{\{b\text{ wins after forcing}\}}]
                         \ge C(k B_t+F_t),                     \tag{2}
\] where the expectation uses \(r\) ordinary ballots.

Here is why (2) suffices. The derivative on the left of the desired comparison is the average of the left side of (2) divided by \(1-\pi\). Indeed to transfer probability between the two names, hold the forced component fixed and transfer \(1/(1-\pi)\) times as much in the ordinary ballot law. The likelihood score per unit transfer there is \(S\Delta\). The function \(kB_t+F_t=1-A_t+B_t\) decreases weakly with \(t\), by coupling each additional forced ballot as changing one ordinary vote into a vote for \(a\). Thus \[
 \mathbb E[r(kB_t+F_t)]\ge n(1-\pi)(1-A+B)
\] by nonnegative covariance of decreasing functions. This gives the result.

We need \(F_t\le z B_t\). The following marked-ballot argument also applies when the other names have fixed initial counts. If the ordinary sample size \(r\) is zero the comparison is immediate. Otherwise mark one of the \(r\) positions. Let \(Y\) count the remaining ballots together with the fixed votes for \(a\). For each of the two rivals \(j\), let \(w_j(y)\) be its tie weight at counts \(y\) and put \(H_j(y)=w_j(y+e_j)/(y_j+1)\). Its win probability is \(r p_j\mathbb E H_j(Y)\). Indeed on a win its count is positive, and marking each of its votes with weight equal to the reciprocal of its count counts the win once.

Write \(f\) for the smaller rival. If \(y_b=y_f\) then \(H_b=H_f\). If \(y_b>y_f\) and \(f\) can win after one extra vote, then \(y_b=y_f+1\), \(f\) is tied with at least \(b\), and an extra vote for \(b\) instead would elect \(b\) outright. Hence \(H_f\le1/[2(y_f+1)]\le1/(y_b+1)=H_b\). If \(f\) cannot win, the inequality is immediate. Pairing the counts of \(b,f\) with their interchange gives \(\mathbb E H_b\ge\mathbb E H_f\), since the larger count is at least as likely to be assigned to \(b\). Multiplying by the shares gives the claim.

On a win by \(b\) we have \(\Delta\ge t\). Thus (2) follows if \(t\ge C\). For the remaining case we use \[
 C\le c_m(r),\qquad c_m(j)\le\sqrt j \quad (j\ge1).
\] The first bound follows by subsampling from \(n\) votes and counting those for an original winner. For the second, the square of the largest centered count is at most \((m-1)/m\) times the sum of their squares by Cauchy--Schwarz. The expected sum is \(j(m-1)/m\). In particular \(t<C\) implies \(r\ge91\) when \(n\ge101\).

\subsection{What would a failure require?}

Consider the election on the \(r\) ordinary ballots and condition on \(b\) winning it. Write \(B',F'\) for the unconditioned probabilities of electing \(b\) or the additional name there. By (1) and the score identity \[
 S B'\,\mathbb E[\Delta\mid b\text{ wins}]\ge C(k B'+F').
\] The forced ballots divide wins of \(b\) into those kept and those lost. They can never newly elect \(b\) or the additional name, so \(F_t\le F'\). If (2) fails, both classes of wins have positive mass. Their conditional means \(h_+,h_-\) of \(\Delta\) obey \[
                  C>h_+\ge t\ge h_-> kC/S.                     \tag{3}
\] Indeed the first inequality follows from \(F_t\le z B_t\) and the last by subtracting the failed inequality from the unforced comparison.

We use a simple bound on a split of an integer distribution at any integer \(t\), with arbitrary assignment of the mass at \(t\). If every atom is at most \(p\), then \[
                   h_+-h_-\ge\frac{1-p}{2p}.                   \tag{4}
\] Write \(l,q\) for the probabilities strictly below and strictly above \(t\). The mean deficits \(d_-=\mathbb E(t-\Delta)_+\) and \(d_+=\mathbb E(\Delta-t)_+\) are at least \(l^2/(2p)+l/2\) and \(q^2/(2p)+q/2\) respectively. This follows by filling the nearest integers with mass \(p\) first, or by summing the arithmetic progression of lower bounds \((l-jp)_+\) for \(j\ge0\). By Cauchy--Schwarz and the triangle inequality in two dimensions, \[
 h_+-h_-\ge(\sqrt{d_-}+\sqrt{d_+})^2
      \ge (l+q)^2/(2p)+(l+q)/2
      \ge (1-p)/(2p).
\] We will show for the distribution conditional on \(b\) winning that \[
                 (1+2Cz/S)p\le1                               \tag{5}
\] with \(p\) its largest atom. This contradicts (3) and proves (2).

\subsection{A bound on the atoms}

We may use \(C\le .805\sqrt r\) for \(r\ge91\). Indeed \hyperref[s15]{field monotonicity} gives \(C\le c_2(r)\), the mean absolute displacement of \(r\) fair signs. This is \(2j\binom{2j}j4^{-j}\) at \(r=2j\) and \((2j+1)\binom{2j}j4^{-j}\) at \(r=2j+1\). Apply the Wallis bound \(\binom{2j}j4^{-j}\le1/\sqrt{\pi j}\).

Use the function \[
 I(v)=\frac1\pi\int_0^\pi e^{-v(1-\cos s)}\,ds .
\] We will use the following bounds. \[
 I(v)\le(1+2v)^{-1/2},\quad
 \sqrt v\,I(v)<.47\ (v\ge1),\quad
 \sqrt v\,I(v)<.41\ (v\ge10).
\] The first follows by using \(e^{-y}\le1/(1+y)\) and integrating by the tangent half-angle substitution. For the others write \(y=\sqrt v\,I(v)\). Differentiating and integrating by parts gives \(y''+2y'+y/(4v^2)=0\). Thus \(e^{2v}y'\) decreases. At 1 we have \(y'<0\), \(y<.47\), and at 10 we have \(y<.41\). These numerical inequalities follow from \[
 e^v I(v)=\sum_{h\ge0}\frac{(v/2)^{2h}}{h!^2}
\] by the even cosine moments. At \(v=1\), the derivative of this series is less than half its value. For example, truncate after \(h=30\) and allow twice the first omitted term for the series and its derivative, using \(e>2.71828\) and \(\sqrt{10}<3.163\).

Suppose first that \(m\ge4\). Let \(Y=X_a\) in the ordinary sample. For a given \(Y\), draw the other \(r-Y\) votes using their relative weights. With the same sequence of other votes for all possible \(Y\), the maximum count among the \(k-1\) regular names other than \(a\), minus \(Y\), decreases strictly in \(Y\). Thus the probability of any particular value is at most the largest atom of \(Y\). On a win by any of these \(k-1\) names, its gap over \(a\) is exactly this variable. By exchangeability and \(B'\ge1/m\), \[
 p\le \frac{m}{m-2}\max_j\Pr(Y=j)
    \le \frac{m}{m-2} I\big(r(m-1)/m^2\big).
\] Indeed \(Y\sim\operatorname{Bin}(r,1/S)\) has variance at least \(r(m-1)/m^2\). The absolute characteristic function is at most \(\exp(-\operatorname{Var}(Y)(1-\cos s))\) by \(1-y\le e^{-y}\). Integrate to bound each atom.

Put \(x_0=\sqrt r/m\ge 9.5/m\). It suffices for (5) to bound \((1+1.61 x_0)p\) by one since \(z/S\le1/m\). For \(m=4\) use \(.41\) in the square-root bound, giving \[
         (1+1.61 x_0)p
       \le .41\cdot 2(4/9.5+1.61)/\sqrt3<1 .
\] For \(5\le m\le49\) use \(.47\) instead. On each interval \([a,b]=[5,8],[9,16],[17,32],[33,49]\) the resulting upper bound \(.47 (a/(a-2))(b/9.5+1.61)/\sqrt{a-1}\) is less than one. For \(m\ge50\) use the first bound on \(I\), noting that \[
 (1-2/m)^2(1+2(m-1)x_0^2)-(1+1.61 x_0)^2
                 \ge -4/m+1.7m x_0^2-3.22 x_0>0 .
\]

When \(m=3\) bound the atom directly by \(3\Pr(\Delta=j)\) at its maximizing index \(j\). The unconditioned characteristic function is \((1-2(1-\cos s)/S)^r\). On the region with nonnegative base it is bounded by \(\exp(-2r(1-\cos s)/S)\). On the remaining region the absolute value is at most \[
             (4/S-1)^r \exp(-2r(1+\cos s)/S).
\] Indeed \(4/S-1\le1\). Thus \[
 (1+2Cz/S)p\le 3\cdot.41\sqrt{S/2}\,
            \left(1/\sqrt r+1.61 z/S\right)(1+(4/S-1)^r).
\] For \(z\ge1/4\) use \(S\le3\), \(z/S\le1/3\) and \((4/S-1)^r\le(7/9)^{91}\). For \(z\le1/4\) use \(S\le9/4\), \(z/S\le1/9\) and bound the last factor by two. Both bounds are strictly below one. This finishes the proof.

\Needspace{14\baselineskip}\section{Tied leaders and a smaller rival}\label{s14}\markright{Tied leaders}
Fix \(n\ge5\). Use \(m=k+1\ge3\) names with \(k\) unit weights including \(a,b\) and an additional name \(j\) of weight \(0\le z\le1\). Normalize by \(k+z\). Use uniform ties. We seek the inequality \[
              \partial_{b-a} Q_b\ge c_m(n)
\] of the \hyperref[s13]{lead reduction}, strictly if \(z<1\). The notation \(\mu_m(n),u_m(n),c_m(n)\) for uniform samples is as in the \hyperref[s15]{field comparison}.

\subsection{A coefficient test}

Write \(c=c_m(n)\), \(S\sim\operatorname{Bin}(n,1/m)\), \(S'\sim\operatorname{Bin}(n-1,1/m)\) and \(\lambda=n/m\). For an integer \(0\le s\le n\), let \(N=n-s\). Give the extra name \(s\) votes, and distribute the remaining \(N\) uniformly over the \(k\) regular names. Write \(M_R\) for the largest regular count and put \[
 A_s=\mathbb E[(M_R-N/k)\mathbbm{1}_{\{j\text{ loses}\}}],
 \qquad L_s=u_k(N)-A_s,\qquad J_s=u_k(N)-\frac{k-1}{k}\frac Nn c .
\] In the experiment with weights \((1,\ldots,1,z)\), writing \(S_z'\sim\operatorname{Bin}(n-1,z/(k+z))\), the derivative is \[
     \partial_{b-a} Q_b=\mathbb E\, d_{S_z'},\qquad
      d_s=\frac n{n-s}\frac k{k-1} A_s\quad(s<n).                \tag{1}
\] Indeed the derivative uses the likelihood score \((k+z)(X_b-X_a)\) on a win by \(b\). Given \(s\) votes for \(j\), average over all ordered pairs among the regular names. The expected difference times the indicator that the recipient wins is \(A_s/(k-1)\). The binomial change from \(n\) to \(n-1\) now gives (1).

At \(z=1\) the result equals \(c\). The new distribution of \(S'_z\) is the distribution of \(S'\) tilted by \(z^s\). Thus it suffices to prove \[
                 \mathbb E[(L_S-J_S)\mathbbm{1}_{\{S\ge l\}}]\ge0
                          \quad (1\le l\le n).                  \tag{2}
\] These are exactly the upper tails with weights \(c-d_s\) for \(S'\) up to a common positive factor. Their full sum from \(l=0\) vanishes and \(L_n=J_n=0\). Use summation by parts. For \(s\le\lambda\), the special name cannot win unless the regular counts are all equal, when \(M_R-N/k=0\). Thus \(d_s=n c_k(N)/N\ge c_k(n)>c\) by subsampling and the field comparison. This proves (2) for \(l\le\lfloor\lambda\rfloor+1\), including strictness at one, which ensures strictness of the final inequality for \(z<1\).

At the other end a simple sufficient condition for \(d_s\le c\) is \[
      n\Pr\{\operatorname{Bin}(n-s-1,1/k)=s-1\}\le c
                     \qquad(\lambda<s<n).                     \tag{3}
\] Indeed \(A_s\le k\,\mathbb E[(Y-N/k)\mathbbm{1}_{\{Y\ge s\}}]\) for \(Y\sim\operatorname{Bin}(N,1/k)\). The truncated first moment on the right, before multiplication by \(k\), equals \((N/k)(1-1/k)\) times the mass in (3), by removing one ballot.

\subsection{A comparison to the largest count}

Use \(M\) for the winning count in a uniform sample on all \(m\) names, \(G\) for its margin over the runner-up, \(g=\mathbb E G\) and \(\mu=\mathbb E M\). Define \[
 R=M-G-\frac{n-M}{k},\quad
 \Pi_l=\frac{\mathbb E[(n-M)\mathbbm{1}_{\{M\ge l\}}]}{n-\mu}.
\] Thus \(R\) is the largest losing count minus the mean of the losing counts. By symmetry, \[
 m\mathbb E[L_S\mathbbm{1}_{\{S\ge l\}}]=\mathbb E[R\mathbbm{1}_{\{M\ge l\}}]
                     \ge(c-g)\Pi_l .                           \tag{4}
\]

For the inequality, \(\mathbb E[R\mid M=s]/(n-s)\) increases with \(s<n\). In comparing consecutive values take \(s\le n-2\), so \(N-1>0\) below. The state \(M=n\) has zero weight in the tilted law. To see the comparison, condition on the winning name. Its opponents have \(N=n-s\) uniform votes conditioned on cap \(s\), reweighted by \(1/(1+T_s)\) where \(T_s\) is the number at the cap. This reweighting can only reduce the expected maximum. If we first drop the weighting and then delete one random vote, the law at \(N-1\) has the same cap and a weight proportional to \(k-T_s\) on the new counts, by examining where a final vote is allowed. Again this reduces the mean maximum compared to the unweighted law at \(N-1\). But after deletion the expected maximum divided by \(N-1\) is at least the old expected maximum divided by \(N\), by counting votes for an original winner. Finally allowing cap \(s+1\) with the new tie weight only adds mass above the previous cap. This proves monotonicity. Now take the nonnegative covariance with \(\mathbbm{1}_{\{M\ge l\}}\) in the law tilted by \(n-M\), noting \(\mathbb E R=c-g\) and \(R=0\) when \(M=n\).

Put \[
 p=\Pr(S\ge l),\quad f=\Pr(S'=l-1),\quad
      \alpha=\frac{(m-2)c}{m(c-g)} .
\] The denominator is positive for \(n\ge5\), since a sample where the losing counts differ has positive probability. As \(u_k(n-s)\) decreases in \(s\) by (2) of the field comparison, \[
 m\mathbb E[J_S\mathbbm{1}_{\{S\ge l\}}]
 \le (c-g)p +\frac{k-1}{k}c\big(\Pr(S'\ge l-1)-p\big)
 = (c-g)(p+\alpha f).
\] Here we used \(\mathbb E J_S=\mathbb E L_S\) and \(m\mathbb E L_S=c-g\). It follows that (2) holds whenever \[
                         \Pi_l\ge p+\alpha f .                 \tag{5}
\]

Two lower bounds will suffice. With \(p=\Pr(S\ge l)\), the same cap comparison as in the field calculation gives \[
                    \Pi_l-p\ge 1-p-\frac{(1-p)^m}{1-\mu/n}.    \tag{6}
\] Also \[
 (1-\mu/n)(\Pi_l-p)
 \ \ge\ (k-1+\mu/n)p-\binom m2(1-l/n)p^2-\frac km f.           \tag{7}
\] Indeed \(\Pr(M\ge l)\ge1-(1-p)^m\ge mp-\binom m2 p^2\). Use this in \[
 (n-\mu)\Pi_l=(n-l)\Pr(M\ge l)-\mathbb E(M-l)_+
\] together with \(\mathbb E(M-l)_+\le m\mathbb E(S-l)_+=m[(\lambda-l)p+\lambda(k/m)f]\).

\subsection{Completing the tail comparison}

Take \(n\ge101\), since \hyperref[s11]{the packing computation} covers \(5\le n\le100\). We need only \(l\ge\lfloor\lambda\rfloor+2\). We use \[
 \frac{\mu}n\le\frac1m+.081,\qquad
 \alpha\le
 \begin{cases}
  1.5 &3\le m\le9,\\
  1.7 &m\ge10,\ \lambda\ge1,\\
  1.85&m\ge10,\ 1/4\le\lambda<1,\\
  2.8&m\ge10,\ \lambda<1/4 .
 \end{cases}                                                    \tag{8}
\] The first inequality follows from the binary bound \(c\le .805\sqrt n\) in the lead reduction. We prove the other constants below.

\subsubsection{Small binomial tails}

For \(p\le1/m\) a sufficient condition in (7) is \[
                        p/f\ge 2(1+\alpha)/k.                 \tag{9}
\] In fact \(l>\lambda\) and \(\mu\ge n/m\) give \(k-1+\mu/n-\binom m2(1-l/n)p\ge k^2/(2m)\), while \(k/m+\alpha(1-\mu/n)\le k(1+\alpha)/m\).

When \(m\ge33\) and \(l<n/8\) we have \(p/f\ge n/(ml)>8/m\) by the mass of \(S=l\), which proves (9). For \(s\ge l\ge n/8\) the left side of (3) is at most \[
                  n\exp(1-n/8+n(e-1)/32)<1
\] using the exponential moment at parameter one. The strict inequality holds at 101 and improves with \(n\). Thus (2) follows in either case.

For \(3\le m\le32\), \(n\ge1024\) and \(s/n\ge b=1/m+.06\), the left side of (3) is at most \[
 n\exp\big(-2n(.06-1/1024)^2\big)<1
\] by the binomial Hoeffding bound. Indeed \(s-1-(n-s-1)/k\ge .06n-1\). For \(l/n<b\) use the identity \[
 \frac pf=\frac1m+\sum_{j=0}^{n-l-1}
                        \prod_{i=0}^j\frac{n-l-i}{k(l+i)} .
\] This follows from \(\Pr(S\ge l)=\Pr(S'\ge l)+f/m\). Keep the first 18 terms, replacing \((l+i)/n\) by \(b+i/1024\) in each factor. The rational calculation (\texttt{tie\_bounds.py}) checks (9) with (8) for the 30 possible field sizes.

For \(101\le n<1024\) find the first \(s>\lambda\) at which (3) holds with one in place of \(c\). The mass on its left decreases for \(s>\lambda\), since the ratio at consecutive indices until it reaches zero is \[
              \frac{k(n-2s)(n-2s-1)}{s(n-s-1)(k-1)^2}\le1 .
\] Thus it suffices to test (9) at \(l=s-1\) if still in range, since \(p/f\) decreases with \(l\). The same calculation uses the first 18 terms with the exact factors. The record gives the smallest rational margins after rounding down.

\subsubsection{Larger binomial tails}

Suppose \(1/m\le p\le1/2\). This upper bound always holds here. To see it, increase the success probability until the mean is the integer \(j=\lceil\lambda\rceil\) and use \(\Pr(S>j)\le1/2\) at that mean. For completeness, \(j\le n/2\) and the ratio of the mass at \(j+d\) to that at \(j-d\) initially is at most one and can cross one only once in the increasing direction. Indeed its consecutive multipliers at \(d=1,2,\ldots\) are \[
 \frac{j^2}{(n-j)^2}
      \frac{(n-j)^2+(n-j)-d(d-1)}{j^2+j-d(d-1)}
\] and increase, with the natural endpoint convention. As the two sums weighted by distance agree by the mean identity, the upper tail is no larger than the lower one.

The lower bound (6) is concave in \(p\), so we can test its endpoints. For \(m\le32\), use \[
 f\le .47/\sqrt{100(m-1)/m^2}
\] by the binomial atom estimate in the lead reduction. Both endpoint comparisons to \(\alpha f\) are strict by the same calculation (\texttt{tie\_bounds.py}).

For \(m\ge33\), the lower bound (6) exceeds \(.49\) throughout this interval. Indeed at \(p=1/m\) it exceeds \(1-1/33-e^{-1}/.888\), and the other endpoint is immediate. When \(\lambda\ge1\) we have \(l\ge3\) and \(f\le .28\). To check the latter, set \(N=n-1\ge100\). The probability of two successes is at most \(2e^{-2+3/N}\) by maximizing the success probability at \(2/N\). For \(3\le h\le N/2\) the maximum mass of \(h\) successes is at most \((2\pi h(1-h/N))^{-1/2}\) by Stirling's inequalities at success probability \(h/N\). Larger counts have smaller masses at the actual success probability. Thus \(\alpha f\le1.7\cdot.28<.49\).

For \(\lambda<1/4\) we have \(m\ge405\) and \(l\ge2\). Then \(p\le\lambda^2/2\le1/32\) by the second factorial moment. Thus (6) is at least \[
 \frac{31}{32}-\frac{e^{-1}}{1-1/405-.081}>.56.
\] Here \(f\) is at most the mass of one success in \(S'\), bounded by \(\lambda\exp(-\lambda+2/m)<.20\). This covers even \(\alpha=2.8\).

When \(1/4\le\lambda<1\), we have \(m\ge102\). For \(l\ge3\), the mass \(f\) is at most that of two successes, bounded by \(\lambda^2\exp(-\lambda+3/m)/2<.20\). This gives \(\alpha f<.49\). For \(l=2\) use \(f\le\lambda\exp(-\lambda+2/m)<.38\). Now \(.024<p<.27\). Indeed \(1-p=(1-1/m)^n(1+\lambda m/k)\), which is bounded above by \(e^{-\lambda}(1+102\lambda/101)\) and below by \(e^{-\lambda(1+1/202)}(1+\lambda)\). Thus (6) exceeds \(.72\) by checking these improved endpoints, using \(1-\mu/n\ge.909\). This exceeds \(1.85\cdot .38\), as required. This completes the proof of (2) given (8).

\subsection{Certifying the bound on the winning margin}

We use the \hyperref[s15]{field comparison}, with the following additional estimates and finite calculations.

\textbf{Large samples in small fields.} For \(3\le m\le9\) and \(n\ge90000\), \(H=\sqrt{n/m}\ge100\). Write \(a(m)\) for the expected largest of \(m\) independent standard normals. Their expected winning margin is \(m(a(m)-a(m-1))\), by deleting one uniformly chosen coordinate. In addition to the lower bound \(u_m(n)/H\ge a(m)-(1+.51m)/H\) used in the field comparison we have \[
           g/H\le m(a(m)-a(m-1))+(1+1.02m)/H.
\] Indeed adding the winner-preserving jitter changes the scaled margin by at most \(1/H\). The margin of a vector is bounded by \(\sqrt2\) times its Euclidean norm, and the mean squared norm of either the centered jittered count vector or projected Gaussian is at most \(m\). Apply (4) of the \hyperref[s18]{entropy estimate}, with \(\eta\le\sqrt{.26m}/H\), giving error at most \(2\sqrt m\,\eta\). The normal integrals are enclosed by the same calculation as in the field comparison.

\textbf{Larger fields.} For \(m\ge10\) in the regions of (10) of that comparison, use the bound \(u_m(n)\ge U\sqrt\lambda\) in Section~\ref{s15}, (4). This gives \[
             g/c\le (1-1/m)(1/U^2+1/(U H))
\] where \(H\) is the tabulated lower bound on \(\sqrt\lambda\). Use the upper field endpoint in each row for \(1-1/m\) and \(1-2/m\). The bounds \(U\) used here are rounded down to three decimals from the recorded calculations. For \(m\ge512\) and \(1/4\le\lambda\le9\) apply the same estimate \(g/c\le1/u+\lambda/u^2\), \(u=u_m(n)\), using the lower bounds for \(u\) by the binomial mass calculation of that comparison, now starting at \(1/4\) with the same step \(1/256\).

For \(\lambda<1/4\) use \(u\ge1-\lambda\), so \(g\le1+\lambda/u\le4/3\) by (4) of the field comparison. The second largest count is at least one unless all ballots agree. Thus \(c-g=\mathbb E R\ge1-m^{1-n}-n/k>.749\) since \(m\ge405\). In particular \(\alpha\le1+g/(c-g)<2.8\).

\textbf{Finite ranges.} Use the same two finite computations as in the field comparison but include the following steps. The record lists upper bounds for \(\alpha\) in thousandths in the lines beginning with the word \texttt{alpha}. The rational calculations of the tail bounds and the other estimates of \(\alpha\) follow in the same file, in units of \(10^{-5}\) for the three tail margins and \(10^{-4}\) for upper bounds on \(\alpha\).

\begin{itemize}
\tightlist
\item
  For \(3\le m\le32\) use the uniform recurrence from 101 ballots through the smaller of 90,000 and its endpoint in the field comparison. Deleting a random name gives \[
                 g=k c_m(n)-\frac{m(k-1)}k\mathbb E c_k(n-S).
  \] Indeed the remaining maximum has mean \(\mu-g/m\) and the remaining total has mean \(kn/m\). To bound the expectation below, the calculation uses binomial weights scaled to \(2^{56}\) at the mode \(\lfloor(n+1)/m\rfloor\). Recur outward by the successive binomial ratios, rounding down to integers. Each weight is underestimated by at most \(n\), since the ratios are at most one. Add \(n(n+1)\) to the denominator sum. In the numerator use the lower endpoints for the slopes, subtracting two units on the \(2^{-40}\) grid. This is valid even at a negative endpoint since the actual slopes are nonnegative. Round the resulting positive mean down and use the upper endpoint for \(c_m\) in the expression for \(g\). Use the lower endpoint in \(c_m-g\) and the upper one for the numerator of \(\alpha\). The signed 128-bit accumulators suffice since there are fewer than \(2^{17}\) terms with individual weights at most \(2^{56}\) and slope magnitudes below \(2^{49}\) on this grid by \(c_k(r)\le\sqrt r\).
\item
  For \(33\le m\le511\) use the cap calculation with the same endpoints, now starting at \(\max(101,\lceil m/4\rceil)\). The margin bound rounds \(c\) down to millionths and subtracts five additional units, covering the error proved there. Round \(u=kc/m\) down on the same grid. With these lower endpoints bound \(g/c\) above by \((1+\lambda/u)/c\), then round the upper bound for \(\alpha\) up to thousandths. This gives at most \(1.634\) for \(\lambda\ge1\) and \(1.847\) for \(\lambda<1\) in this calculation.
\end{itemize}

The endpoints meet the infinite ranges above. This proves (8) and finishes the tied-leader comparison. The reproduction script runs both finite calculations with the extra steps enabled and then checks all the rational inequalities in the tail and margin bounds.

\Needspace{14\baselineskip}\section{The slope decreases with the number of names}\label{s15}\markright{Field sizes}
In a uniform election with \(n\) independent ballots on \(m\) names write \(M\) for the largest count, \(T\) for the number of names tied there, and \(G\) for the difference between the two largest counts, zero at a tie. Define \[
 \mu_m(n)=\mathbb E M,\qquad u_m(n)=\mu_m(n)-n/m,\qquad
 c_m(n)=\frac{m}{m-1}u_m(n).
\] The last quantity is the response of a Plurality winning probability at uniformity to a transfer from one other name. Its reciprocal is the \hyperref[s1]{minimax cutoff}.

\textbf{Theorem 12 (Field comparison).} For all \(n\ge5\) and \(m\ge3\), \[
                       c_{m-1}(n)>c_m(n).
\] The starting point is sharp since \(c_2(4)=3/2<14/9=c_3(4)\). This resolves the comparison of field sizes in the \hyperref[s11]{packing reduction}. It does not by itself establish the cutoff inequality at nonuniform shares.

The main argument compares two effects of removing one name. If it wins outright, deleting it costs the winning margin. Distributing the deleted votes among the remaining names recovers part of this loss, with a gain each time one of those votes encounters a tie. A pair of identities about the last ballot puts the two terms on the same scale.

\subsection{How ties and margins depend on the winning count}

At fixed \(m,n\), conditional on \(M=h\) the number \(T\) of leaders is stochastically decreasing in \(h\), and \(G\) is stochastically increasing. In particular \[
 \mathbb E[M\mathbbm{1}_{\{T\ge2\}}]\le\mu_m(n)\mathbb E(T-1),\qquad
 \mathbb E[MG]\ge\mu_m(n)\mathbb E G.                          \tag{1}
\]

Here is a proof. Use occupancy weights \(\prod_j 1/x_j!\) at a fixed total and upper bounds on the counts. We use the following elementary comparison. The odds for a specified coordinate to be at its cap rather than strictly below it increase when the total increases, decrease when any other cap increases, and decrease when its own cap increases. For the first two assertions write the coordinate weights as \(a_x/x!\), where \(a_x\) is the convolution of the other truncated factorial sequences at the remaining total. The convolution is log concave. Raising the total therefore tilts the weights toward larger \(x\), and raising an outside cap tilts toward smaller \(x\), since the new convolution divided by the old one increases in the remaining total. These facts follow by multiplying the lower triangular Toeplitz matrices for the sequences. Log concavity with interval support gives nonnegative minors of order two, preserved by multiplication. Equivalently for the cap change, convolve a pair of sequences ordered by likelihood ratio with the same log-concave sequence, and expand each two-by-two minor of the new pair. For the own-cap assertion the ratio of the last weight to the sum of the preceding ones decreases along any log-concave sequence, by comparing each earlier weight to the last. The comparisons extend across zeros by cross multiplication.

For \(j\ge1\), the ratio of the probabilities of \(T=j+1\) and \(T=j\) at maximum \(h\) is \((m-j)/(j+1)\) times just such odds. Fix \(j\) names at \(h\), set one more cap at \(h\) and all remaining caps at \(h-1\), with residual total \(n-jh\). When \(h\) increases, the total decreases and every cap increases, proving likelihood ratio decrease. The feasible multiplicities form an interval. Their lower endpoint is \(\max(1,n-m(h-1))\) and their upper endpoint is \(\min(m,\lfloor n/h\rfloor)\), both nonincreasing.

Conditional on a unique winner of count \(h\), the other \(m-1\) counts have total \(n-h\) and cap \(h-1\). The probability that all are at most \(h-d\) for \(d\ge1\) increases in \(h\). Indeed write this probability as the product of the factors for lowering one cap by one at a time, in a fixed order for \(d-1\) rounds. Each factor increases by the same odds comparison. A zero numerator causes no difficulty, since feasibility of the lower caps persists as \(h\) increases. This proves the assertion on \(G\) after multiplication by the probability of a unique winner.

\subsection{The last ballot}

Let \(t_m(r)\) be the expectation of \(T-1\) on \(r\) ballots, including \(t_m(0)=m-1\). We have \[
 \mu_m(r+1)-\mu_m(r)=\frac{1+t_m(r)}m,\quad
 \mathbb E[M\mathbbm{1}_{\{T=1\}}]=\frac nm(1+t_m(n-1)).             \tag{2}
\] The maximum increases when the final ballot goes to any leader. Equivalently, deleting a random ballot decreases it if that ballot names the unique winner. In particular \(u_m(r)\) increases weakly and (1) implies \[
 u_m(r)\le (r/m)t_m(r-1)+\mu_m(r)t_m(r) \qquad (r\ge1).            \tag{3}
\] Also \(u_m(r)\ge (r/n)u_m(n)\) for \(r\le n\) by counting ballots for an original winner in a random subsample.

Write \(\lambda=n/m\), \(u=u_m(n)\), and \(g=\mathbb E G\). Then \[
              (u+1/m)g
 \ \le\ \mathbb E[M\mathbbm{1}_{\{T=1\}}]+\frac2m\mathbb E[M\mathbbm{1}_{\{T=2\}}]
 \ \le\ \lambda+u.                                              \tag{4}
\] For the proof expose the last ballot. Conditional on the previous counts, sum the new margin over choices of a name for that ballot that subsequently wins outright. This sum is the old margin plus the old number of leaders. Hence \[
               \mathbb E[MG]=\lambda(g_{n-1}+1+t_m(n-1)),
\] where \(g_{n-1}\) is the mean margin one step earlier. Conversely on deleting a ballot from a unique leader the margin falls by one. Deleting one from a unique second name can increase it by one, with probability at most \((M-G)/n\). At a tie only a two-way tie can produce a positive margin after deletion. Thus \[
              n(g_{n-1}-g)\le -g+2\mathbb E[M\mathbbm{1}_{\{T=2\}}].
\] Combine these facts with (1) and (2).

\subsection{Removing a name}

Put \(k=m-1\), \(\rho=n/k\), \(v=u_k(n)\) and \(S\sim\operatorname{Bin}(n,1/m)\). Let \(w_s=\Pr(S\ge s)\), and write \[
 C=\sum_{s=1}^n w_s t_k(n-s).
\] Deleting one name lowers the expected maximum by \(g/m\). Conditional on the number \(S\) of deleted ballots, the remaining votes are uniform on \(k\) names. Restore the sample to size \(n\) with fresh votes. By (2) the mean gain is \((\lambda+C)/k\). Consequently \[
                  v=u+C/k-g/m .                                \tag{5}
\] Suppose the claimed strict comparison fails. Then \(v\le (1-1/k^2)u\), so that \[
             C\le kg/m-u/k.                                    \tag{6}
\] We will use the lower bound \(C\ge y v\), where either of these choices works when \(\lambda\ge1\). \[
 y_1=\frac{\lambda(1-(\lambda+2)/(2n))}{u+2\rho+(\lambda+2)/2+1},
 \qquad
 y_2=\frac{\lambda-1-\lambda/(2m)}{u+2\rho}.                     \tag{7}
\] Together with (5) and \(v\le(1-1/k^2)u\), this gives \[
             g\ge g_0=\left[\frac m{k^2}
                    +\left(1-\frac1{k^2}\right)\frac mk y\right]u.
                                                                    \tag{8}
\]

To prove (7), multiply (3) for \(k\) names at \(r=n-s\) by \(b_s\ge0\) and sum over \(1\le s\le n\), counting the last inequality at \(r=0\) as trivial. The left side is at least \(v\sum_s(1-s/n)b_s\). On the right the coefficient at \(t_k(n-s)\) is at most \[
               (u+\rho)b_s+\frac{n-s+1}k b_{s-1},
               \qquad b_0=0 .
\] For \(b_s=w_s/(u+2\rho+s+1)\) this is at most \(w_s\), using \(\frac{n-s+1}k w_{s-1}\le(\rho+s) w_s\) from the binomial mass ratio. Since \(\sum w_s=\lambda\) and \(\sum s w_s\le\lambda(\lambda+2)/2\), Jensen's inequality for the convex decreasing function \((1-s/n)/(u+2\rho+s+1)\) proves the first choice. For the second take \(b_s=w_{s+1}/(u+2\rho)\) and use \(\sum_s s w_{s+1}=\mathbb E[S(S-1)]/2\le\lambda^2/2\).

\subsection{A refinement for a bounded number of ballots per name}

At small \(\lambda\) use the middle expression in (4) to control the margin. For an integer \(H>\rho\) define \[
 \beta=\rho/(H-\rho),\qquad
 J=\lambda\beta/(1-e^{-\lambda\beta}),\qquad
 P_H=\Pr(M\le H).
\] Then \[
          (u+1/m)g
       \le \lambda+H P_H+\frac{2(\lambda+u)}m
                      +\frac m{m-2} J C.                       \tag{9}
\]

To see this let \(t_j^H(r)\) denote the expectation of \((T-1)\mathbbm{1}_{\{M\ge H\}}\) with \(j\) names and \(r\) ballots. The part of \(\lambda t_m(n-1)\) on heights below \(H\) is at most \(H P_H\), by (2) restricted to increments to heights at most \(H\). Delete a random name in the remaining comparison on \(n-1\) votes. With \(T\ge2\) and \(M\ge H\) this reduces \(T-1\) on average by \(T/m\le2(T-1)/m\) and leaves the height unchanged. Thus with \(S'\sim\operatorname{Bin}(n-1,1/m)\), \[
 \lambda t_m^H(n-1)\le\frac m{m-2}\lambda\mathbb E t_k^H(n-1-S')
             =\frac m{m-2}\sum_{s=1}^n s\Pr(S=s)t_k^H(n-s).
\] Write \(a_s=t_k^H(n-s)\). Adding one vote preserves the current leaders unless a vote hits one of them, whose number is at most \(n/H\) on heights at least \(H\). Hence \(a_{s-1}\ge (1-\rho/H)a_s\) for \(s\ge2\). In particular \(a_s/(1+\beta)^s\) decreases. Since \(s\Pr(S=s)/w_s\) increases by the decreasing binomial successive ratios, the ratio of the last sum to \(\sum_s w_s a_s\) is at most its value on replacing \(a_s\) by \((1+\beta)^s\). When the denominator vanishes the sum is zero. Otherwise the replacement gives \[
 \frac{\lambda \beta/(1+\beta/m)}{1-(1+\beta/m)^{-n}}\le J
\] by \(\log(1+x)\ge x/(1+x)\) and monotonicity of \(x/(1-e^{-x})\). Now \(\sum_s w_s a_s\le C\), proving (9).

\subsection{Comparing the bounds on infinite ranges}

We give the numerical details so that only inequalities between explicit constants, plus bounded integer ranges, remain to be checked. The constant calculation (\texttt{field\_bounds.py}) uses rational arithmetic and supplies the record. For \(x\ge0\) it brackets \(e^{-x}\) by \[
 (1-x/2^{25})_+^{2^{25}}\quad\text{and}\quad
 (1+x/2^{25})^{-2^{25}}
\] with outward rounding on a grid of step \(10^{-18}\) at the base and at each squaring. Square roots used as upper bounds are rounded up on the same grid.

For every \(h\), \(P_h=\Pr(M\le h)\le\Pr(X_1\le h)^m\) with \(X_1\sim\operatorname{Bin}(n,1/m)\). Indeed conditional on one count, the probability of caps on any collection of the other names increases in that count by deletion of ballots. Thus imposing the cap on the first count reduces the chance of all those other caps, and iteration proves the bound.

\subsubsection{Large numbers of votes per name}

Suppose \(m_0\le m\le m_1\) and \(\lambda\ge H^2\) in the following table. Put \(a_j=j/(j-1)^2\), \(b_j=(1-1/(j-1)^2)j/(j-1)\), with \(a_\infty=0\) and \(b_\infty=1\). It suffices to have \(u/\sqrt\lambda\ge U\) with \[
 \left(a_{m_1}+b_{m_1}
    \frac{1-1/H^2-1/(2m_0)}{U/H+2m_0/(m_0-1)}\right)U
                  > \frac1U+\frac1H .                         \tag{10}
\] In fact the left side bounds \(g/\sqrt\lambda\) below by (7) and (8) with \(y_2\), while the right side bounds it above by (4). Both \(a_m,b_m\) decrease on these ranges, and the product of \(u\) with \(y_2\) increases with \(u\).

\[
\begin{array}{rr|r|c}
 m_0&m_1&H& \text{lower bound on }U\\ \hline
 10&10&40&1.359\\
 11&11&25&1.394\\
 12&14&24&1.444\\
 15&17&15&1.533\\
 18&20&12&1.608\\
 21&31&12&1.688\\
 32&63&7&1.806\\
 64&127&5&2.027\\
 128&\infty&4&2.228\\
 512&\infty&3&2.588
\end{array}
\]

Here is the uniform lower bound used for \(U\). For an integer \(j=\lambda+x\sqrt\lambda\), \(0\le x\le6\), set \(z=1+x/H\). A decreasing lower bound on \(\sqrt\lambda\Pr(X_1=j)\) is \[
 f(x)=\frac1{\sqrt{6.2832\,z}}\exp\left(
 -\frac{x^2}{2(1-z/m_0)}
 -\frac{1+1/(m_0-z)}{12H^2}\right).
\] Indeed Stirling's inequalities give the first prefactor using \(j(1-j/n)\le\lambda z\), and the factorial remainders cost at most \(1/(12j)+1/(12(n-j))\). In the Bernoulli relative entropy term \(n D(j/n\Vert 1/m)\) use Taylor's theorem with second derivative \(1/(p(1-p))\le m/(1-z/m_0)\) over the interval.

For \(s\ge0\), the probability of \(X_1>\lambda+s\sqrt\lambda\) is at least \(\int_{s+1/H}^6 f(x)\,dx\) when the lower endpoint is at most six. Indeed place a rectangle of width \(1/\sqrt\lambda\) to the right of each lattice point and use monotonicity. Since \(M\ge\lambda\) always, integration of its survival probability gives \[
 \frac{u}{\sqrt\lambda}\ge
  \int_{1/H}^6\left[1-\exp\left(-m_0\int_b^6 f(x)\,dx\right)\right]\,db .
\] Use lower rectangular sums with step \(1/2048\) in both integrals, dropping any incomplete interval on the left and rounding \(f\) down on the exponential grid before summation. This rational lower bound is \(U\). The table rounds down further for display. Test (10) with the calculated bound.

\subsubsection{Bounded numbers of votes per name in large fields}

Take \(m\ge512\) and \(1\le\lambda\le9\). Cover the latter interval by intervals \([L,R]\) of length \(1/256\). For \(0\le j\le40\) we have \[
 \Pr(X_1=j)\ge
 \exp\left(-R\left(1+\frac1{2\cdot511}\right)\right)
      \frac1{j!}\prod_{i=0}^{j-1}(L-i/512).
\] This uses \(\log(1-p)\ge-p-p^2/(2(1-p))\). Sum these bounds from \(h+1\) to 40 to obtain \(d_h\). Thus \(P_h\le p_h=\exp(-512d_h)\) and \(u\ge u_0=\sum_{h=0}^{39}(1-p_h)-R\). Use the indicated outward rounding.

Since \(b_m>1\), (8) gives \(g\ge g_1\) where \(g_1\) is the larger of \(u_0 y_1,u_0 y_2\) with \(u_0\) in the denominators. Use \(\rho\le512R/511\), \(n\ge512L\) and endpoint bounds in each individual term, omitting a negative choice. Each interval gives one of the following strict contradictions. \[
\begin{aligned}
 g_1&>1+R/u_0,\\
 g_1\left(1-\frac{512J_0}{510u_0}\right)&>
       \frac{R+H p_H+2(R+u_0)/512}{u_0},
\end{aligned}
\] where in the second comparison \(H\) is some integer from 2 to 23 greater than \(512R/511\). Use \(J_0\) defined as \(J\) in (9) at the upper endpoints for \(\lambda,\rho\), rounding up. The first contradicts (4) and the second contradicts (9) using \(C\le g\) from (6).

\subsubsection{Two through nine names at large sample sizes}

For \(j=2,\ldots,9\), \(n\ge10^6\), put \(H_j=\sqrt{n/j}\). Write \(a(j)\) for the expected maximum of \(j\) independent standard normals. The \hyperref[s18]{entropy comparison}, applied to a uniform profile conditional on one specified winner, gives \[
        \left|u_j(n)/H_j-a(j)\right|\le(1+.51j)/H_j.
\] Indeed the discrete winner has probability \(1/j\). The conditional mean error for the centered jittered counts is at most \(\sqrt{.26j}\sqrt j/H_j\) by Section~\ref{s18}, (2), while the winner's jitter costs at most \(1/H_j\). Projecting the normal variables to have zero sum subtracts their common sample mean, independent of their rankings.

The calculation encloses \(a(j)\) by integrating \(1-\Phi(x)^j-(1-\Phi(x))^j\) on the positive axis. Use the interval \([0,8]\), adding \(10^{-10}\) for the tail by the normal density bound. Use the decreasing rectangular sums at spacing \(1/2048\). At the grid points enclose \(\Phi\) by the trapezoid rule with the same spacing using \(|\phi''|\le1\), and \(0.39894228<1/\sqrt{2\pi}<0.39894229\). The accumulated trapezoid error is at most \(1/2048^2\). Multiplying the interval for \(u_j(n)/H_j\) by \(\sqrt j/(j-1)\) gives disjoint, strictly descending intervals for \(c_j(n)/\sqrt n\).

\subsection{Finite ranges and coverage}

The \hyperref[s16]{sparse-field argument} handles \(m\ge n-1\). Its short initial range uses the \hyperref[s11]{integer table} for \(5\le n\le100\) and every \(m\). In the remaining comparisons \(m<n\) and \(\lambda>1\).

\begin{itemize}
\tightlist
\item
  The uniform recurrence compares \(m-1\) and \(m\) from five ballots through \(10^6\) for \(3\le m\le9\), through 16,000 for \(m=10\), through 9,000 for \(11\le m\le14\) and through 5,000 for \(15\le m\le32\).
\item
  The cap convolution compares from \(\max(101,m)\) through \(49m\) for \(33\le m\le63\), through \(25m\) for \(64\le m\le127\) and through \(16m\) for \(128\le m\le511\).
\item
  These endpoints meet or overlap the infinite ranges just proved. Fields of size at least 512 need only the infinite ranges and the sparse comparison. This completes the proof.
\end{itemize}

\subsubsection{Uniform recurrence}

At time \(q\) on \(j\) uniform names set \(A_{s,r}(q)=j^r V_{S,r}(q)\), with \(|S|=s\) in Section~\ref{s17}. The exponent \(r\) counts extra votes. Initially \(A_{s,0}=1\) and \(A_{s,r}=0\) for \(0<r<s\). Suppressing time \(q\) on the right, first fill the diagonal and then update the stored entries by
\[
\begin{aligned}
 A_{s,s}&=A_{s,0}+\sum_{h=1}^{j-s}(-1)^{h-1}\binom{j-s}{h} A_{s+h,s},\\
 A_{s,r}(q+1)&=\frac{q+1}{j(q+1+r)}
     \{sA_{s,r+1}+(j-s)(A_{s,r}-A_{s+1,r})\},\qquad 0\le r<s .
\end{aligned}
\]
Omit the last term for \(s=j\). Summing \(A_{1,0}(q)\) for \(0\le q<n\) gives \(\mu_j(n)\) by (2) above. Use fixed point with \(B=384\) fractional bits for \(j\le9\) and \(B=1728\) for larger fields. Checked signed integers have \(B+64\) magnitude bits. In units of the last place, each step costs at most one rounding unit. At fixed \(s\), after substituting the diagonal if needed, the absolute coefficients of previous errors of that size sum to \((q+1)/(q+1+r)\le1\), since the two numerators carry weights \(s\) and \(j-s\). Larger sets cost at most \(2^{j+1}\) times the previous maximum among them. Iterating the triangular bound up to \(N\) gives \[
              E\le N\sum_{l=0}^{j-1}(N2^{j+1})^l .
\] At \((j,N)=(9,10^6)\) and \((32,16000)\) respectively, \((1+2NE)2^{-B}<2^{-40}\). Thus final truncation on the grid of step \(2^{-40}\) gives error less than two units, and a difference greater than four certifies strict order. The record gives the minimum difference in those units at each field size.

\subsubsection{Cap convolution}

Write \(A_{m,h}(r)=\Pr(M\le h)\) with \(r\) uniform draws. Compute these from \(A_{1,h}(r)=\mathbbm{1}_{\{r\le h\}}\) by conditioning on the count of the last name. \[
      A_{m,h}(r)=\sum_{j=0}^h \Pr(\operatorname{Bin}(r,1/m)=j)
                                           A_{m-1,h}(r-j).
\] Use zero outside the feasible range. Sum \(1-A_{m,h}(n)\) over \(0\le h<H\). In the first run \(m\le127\), \(n\le3200\), \(H=128\), and \(n/j\le51\) for both fields \(j\) in a comparison. In the second run these bounds are \(511,8192,72,17\). With \(\rho_0=51,17\) respectively the omitted sum is at most \[
                     nm (e\rho_0/H)^H e^{-\rho_0}
\] by a union bound and the exponential binomial tail bound.

Use downward rounding on a grid of step \(2^{-55}\). Update the binomial probabilities by adding one draw, taking the weighted average with weights \((m-1)/m,1/m\) of the entries at \(j,j-1\). This costs at most \(n\) units of error. Thus a convolution step adds at most \((H+1)n+1\) units to the maximum previous error, since all probabilities are bounded by one. The binomial numerators fit in 64 bits since \(m<512\). The convolution sum fits in 128 bits since the binomial weights sum to at most one before multiplication by the grid scale. Including truncation of the final slopes and the tail above, the absolute error of each slope is less than \(4\cdot10^{-6}\). All computed differences exceed \(10^{-5}\).

\subsubsection{Reproduction}

The new computations use Python 3.12 and C++20 with Boost.Multiprecision and 128-bit integers. Keep assertions enabled. The record lists first the uniform recurrence, then the cap convolution and finally the rational inequalities.

\begin{verbatim}
g++ -std=c++20 -O3 field_anchor.cpp -o fa
g++ -std=c++20 -O3 field_caps.cpp -o fc
./fa
./fc
python3 field_bounds.py
\end{verbatim}

\Needspace{14\baselineskip}\section{When names outnumber ballots}\label{s16}\markright{Sparse fields}
Let \(\mu_m\) be the expected largest count in \(n\) independent uniform draws on \(m\) names and put \(c_m=(m\mu_m-n)/(m-1)\). This is the linear response of a Plurality probability at the uniform law.

\textbf{Theorem 13 (Sparse fields).} For \(n\ge5\) and \(m\ge3\) with \(m\ge n-1\), \[
                         c_{m-1}>c_m .
\] For \(5\le n\le100\) the \hyperref[s11]{integer proof} gives this even without the condition \(m\ge n-1\). The proof below is analytic for \(n\ge101\). In particular it covers arbitrary sample sizes with arbitrarily more names than ballots. Strict decrease is one ingredient in the \hyperref[s11]{leading-comparator test}. This result concerns the slope itself.

\subsection{Coupling through one less popular name}

Take \(N=n-1\ge100\), \(m\ge N\), \(k=m-1\), \(\lambda=N/m\le1\). Write \(X\) for the counts in \textbf{\(N\)} uniform draws on \(m\) names, \(M\) for their maximum and \(T\) for the number at that maximum. Put \(v=1-z\) and define \[
 A(X)=\int_0^1
  \left(\frac1m\sum_{j=1}^m z^{X_j}-z^M\right)
   (1-v/m)^{-n-1}\,dz .
\] Then \[
             \frac{k^2}{n}(\mu_k-\mu_m)
                    =(k/m)^2\,\mathbb E[T A(X)].              \tag{1}
\]

To see this, give one name weight \(z\) and the other \(k\) names weight one, then divide by \(k+z\). Increasing the share of the last name at the expense of equal parts from the others differentiates the expected maximum in \(n\) draws. The derivative divided by \(n\) is the probability that the last name attains the maximum in the first \(N\) draws, minus the average such probability for a regular name. Ties count in full since the extra vote increases the maximum by one precisely at any current leader. The change in share per unit \(z\) is \(k/(k+z)^2\). Relative to the uniform law the likelihood factor is \((m/(k+z))^N z^{X_j}\) when \(j\) is the special name. Average over the \(m\) ways to specify it. The signed difference for the reverse change, before the common likelihood factor, is \[
 \frac1m\sum_j z^{X_j}
    \left(\frac{T-\mathbbm{1}_{\{X_j=M\}}}k-\mathbbm{1}_{\{X_j=M\}}\right)
    =\frac Tk\left(\frac1m\sum_j z^{X_j}-z^M\right).
\] Integration proves (1). It suffices to show the right side is at least one, since the exact necessary comparison for strict slope decrease is \(k^2(\mu_k-\mu_m)>n-\mu_m\).

\subsection{Counting the ties}

Write \[
 p_h=\Pr(M=h),\quad F_h=\Pr(M\le h),\quad b_h=\mathbb E[T\mathbbm{1}_{\{M=h\}}],
 \qquad q_h=\Pr(M=h,T=1).
\] We have \(p_h\le(b_h+q_h)/2\) and \[
 q_{h+1}\le\frac{\lambda}{(h+1)(1-\lambda/h)}b_h
                       \qquad(h>\lambda).                    \tag{2}
\] Indeed let \(b'_h\) use \(N-1\) draws. A final vote at one of the leaders of height \(h\) produces a unique leader of height \(h+1\). Conversely the last vote hits that unique leader with conditional probability \((h+1)/N\). Thus \(q_{h+1}=\lambda b'_h/(h+1)\). If the last vote misses those leaders, their number cannot decrease and their height stays the same. There are at most \((N-1)/h\) of them, proving (2).

We also have \[
                 b_h\ge m\Pr\{\operatorname{Bin}(N,1/m)=h\}F_h .      \tag{3}
\] Conditional on the first count, the other counts come from uniform draws on the remaining names. The probability all those counts are at most \(h\) increases with the first count, by deleting draws. Thus among first counts at most \(h\), imposing the remaining caps increases the chance of the top value \(h\). Sum over the possible first names.

\subsection{An integral bound at a given height}

Write \(a_h=\mathbb E[T A(X)\mathbbm{1}_{\{M=h\}}]/b_h\) when \(b_h>0\). Then \[
 a_h\ge A_h^0(\lambda)
   :=\int_0^1 e^{\lambda v}\big[1-\lambda v-(1-v)^h\big]\,dv .
\] This follows from \(z^j\ge 1-jv\) and the lower bound \(e^{\lambda v}\) on the weight. The bracket is nonnegative. For \(3\le h\le7\) we use the sharper bound \[
 a_h\ge A_h^1(\lambda)
    :=A_h^0(\lambda)+(.155\lambda^2+.094\lambda^3)
                      \int_0^1 e^{\lambda v}v^2\,dv .                \tag{4}
\]

Indeed by symmetry the size-weighted expectation defining \(a_h\) is conditional on the first count being \(h\) and the others at most \(h\). For any one other count, its law dominates a \(\operatorname{Bin}(N-h,1/k)\) variable truncated to values at most \(h\), by the same deletion argument as in (3). The correction \(z^j-1+jv\) increases with \(j\). At \(j=2\) it equals \(v^2\) and at \(j=3\) it is at least \(2v^2\). Thus use just these two probabilities of the original binomial, which truncation increases. After multiplication by \(k/m\) the two probabilities are respectively at least \[
  \frac{.99\cdot .93\cdot .92}{2e}\lambda^2>.155\lambda^2,\qquad
  \frac{.99\cdot .93\cdot .92\cdot .91}{6e}\lambda^3>.047\lambda^3.
\] Here \((1-1/k)^{N-h-j}\ge e^{-1}\) since \(N-h-j\le k-1\). This proves (4).

Both lower bounds decrease in \(\lambda\) on \([0,1]\). For \(A_h^0\) the integrand derivative is \(-e^{\lambda v}(\lambda v^2+v(1-v)^h)\). For \(A_h^1\) the additional derivative is bounded above by \((.310+.282+.155+.094)\lambda v^2 e^{\lambda v}\). Both increase in \(h\) within their ranges.

\subsection{Summing the heights}

Put \(g=(k/m)^2\ge .98\). For a range beginning at \(h=l+1\), (2) gives \[
 \sum_{h>l}p_h\le
 \frac{\lambda b_l}{2(l+1)(1-\lambda/l)}
 +\sum_{h>l}\left(\frac12+
   \frac{\lambda}{2(h+1)(1-\lambda/h)}\right)b_h .             \tag{5}
\] We bound the coefficients in the sum by \(g a_h\) and cover the initial term together with \(F_l\). Terms at impossible heights can simply be omitted.

First, for \(4\le h\le7\), \[
    g a_h\ge .98 A_4^1(1)>.64>
                       \tfrac12+\tfrac{1}{2\cdot5(1-1/4)}.
\] Here \(\int_0^1 e^v v^2\,dv=e-2\), and \(\int_0^1 e^{1-z}z^4\,dz=24e-65\). For \(h\ge8\) use \(\int_0^1 e^{1-z}z^h\,dz\le1/h\), by \(\log z\le z-1\). Hence \[
         g a_h\ge .98(e-2-1/8)>.58>
                       \tfrac12+\tfrac{1}{2\cdot9(1-1/8)} .
\] The remaining estimates use (3) in the form \[
 b_2\ge \frac{99}{2e}\lambda F_2,\qquad
 b_3\ge\frac{99\cdot98}{600e}\lambda^2 F_3.
\] These follow from the binomial probabilities and \(N\ge100\). The decimal bounds below follow by elementary integration, using \(2.71828<e<2.71829\) or the indicated truncations of the exponential series.

\begin{itemize}
\tightlist
\item
  If \(\lambda>.7\), take \(l=3\). We have \(g a_3\ge .98 A_3^1(1)>.57\), using \(\int_0^1 e^{1-z}z^3\,dz=6e-16\). Also \(b_3>2.9 F_3\), so \(g a_3 b_3\) covers \(F_3\) and the initial term of (5), since \(1/2.9+3/16<.57\).
\item
  If \(\lambda\le .7\), the \(h=3\) coefficient inside the sum of (5) is at most \(.5+.7/[8(1-.7/3)]<.615\). We have \(g a_3\ge .98 A_3^1(.7)>.62\). This last bound follows already by using \(1+.7v+(.7v)^2/2\) in the integral.
\item
  For \(.25<\lambda\le .7\), take \(l=2\). Here \(b_2>4.5 F_2\) and \(g a_2\ge .98 A_2^0(.7)>.43\) by using \(1+.7v\). Since \(1/4.5+.7/[6(1-.7/2)]<.43\), this covers \(F_2\) and the initial term.
\item
  For \(\lambda\le .25\), take \(l=1\). We have \(g a_2\ge .98 A_2^0(.25)>.61\) using \(1+.25v\). This exceeds the \(h=2\) coefficient. Finally \(b_1=N F_1\), and \(g a_1\ge .98(1-\lambda)/2>.36\) covers \(1/N+\lambda/[4(1-\lambda)]\).
\end{itemize}

Thus \(\sum_h g a_h b_h\ge1\). Equation (1) finishes the proof.

\Needspace{14\baselineskip}\section{A recurrence for win probabilities}\label{s17}\markright{Occupancy recurrence}
Let \(X\) count independent votes, each drawn from a distribution \(p\) on \(m\) names. Break ties uniformly. The win probabilities through \(n\) ballots admit an exact computation in \(O(nm^2 2^m)\) arithmetic operations and \(O(m2^m)\) registers. In particular this is linear in the number of ballots at any fixed field size. The exponent depends on the number of \textbf{different shares} if repeated shares are present, as described below.

No root-finding or enumeration of a growing count lattice is needed. All steps use addition, subtraction, multiplication, and division by positive integers. The formulas work as polynomial identities in the shares. For instance they also give fixed-order derivatives at the same linear cost in the sample size when the field and derivative order are fixed.

\subsection{State variables}

Take a nonempty subset \(S\) of size \(s\). For a subset \(B\subseteq S\) of size \(r\), define \[
 V_{S,r}(n)=\left(\prod_{j\in B}p_j\right)
   \Pr\left\{\text{every member of }S\text{ is tied for the maximum of }
                    X+\mathbf 1_B\right\}
\] on \(n\) random ballots. Here \(\mathbf 1_B\) adds one vote to each of the \(r\) names. Other names may share the maximum. In particular a one-element \(S\) simply has to attain it.

The definition does not depend on the choice of \(B\) within \(S\). Indeed at final height \(k\) the members of \(S\) contribute a common numerator \(\prod_{j\in S}p_j^k\) and factorials \((k-1)!^r k!^{s-r}\). All relations hold with zero shares by continuity.

Keep only \(0\le r<s\). At time zero set \(V_{S,0}=1\) and the other stored entries to zero. Before a step form the additional entries at \(r=s\) by \[
 V_{S,s}=\left(\prod_{j\in S}p_j\right)V_{S,0}
      +\sum_{\varnothing\ne U\subseteq S^c}
            (-1)^{|U|-1}V_{S\cup U,s}.
 \tag{1}
\] For this formula the old height of every member of \(S\) is the same. If an outside name prevents a win at that height but the extra votes permit it, the maximum of the outside counts is exactly one larger. Use inclusion-exclusion over the outside names at this new height, keeping the condition that none is above it. Each term is the state on the right with the extra votes assigned to \(S\).

\subsection{Adding a ballot}

For \(0\le r<s\) the update is \[
 V_{S,r}(n+1)=\frac{n+1}{n+1+r}
  \left[s V_{S,r+1}(n)+
    \sum_{v\notin S}p_v\big(V_{S,r}(n)-V_{S\cup\{v\},r}(n)\big)\right].
 \tag{2}
\] Condition on the last vote. A vote outside \(S\) prevents the required tie precisely when that name was also at the maximum on the event in question. A vote in \(S\setminus B\) gives the next state \(V_{S,r+1}(n)\). If it goes to \(j\in B\), the contribution is \[
                   V_{S,r+1}(n)-\frac{V_{S,r}(n+1)}{n+1}.
\] Indeed among the \(n+1\) ordinary votes before the additions the counts on \(B\) are one lower than those on \(S\setminus B\). By exchangeability in time the probability of being last is the count divided by \(n+1\). This proves (2).

At each \(n\) the chance of electing \(i\) is \[
                 Q_i=\sum_{S\ni i}\frac{(-1)^{s-1}}s V_{S,0}(n).
 \tag{3}
\] When \(i\) is among \(t\) leaders its weight is the integral from zero to one of \((1-x)^{t-1}\) expanded by the binomial theorem. Otherwise the sum gives zero.

\subsection{Complexity and equal-share groups}

For (1) at each fixed \(s\) use signed subset summation on supersets. Start with \((-1)^{|T|}V_{T,s}\) at \(|T|>s\) and zero elsewhere. For each of the \(m\) names in turn, at every set not containing that name add the value at the set enlarged by it. After processing all names each entry is the sum over its supersets, by induction on the processed names. Multiply by \((-1)^{s+1}\) at size \(s\). This costs \(O(m2^m)\) per size. Equations (2) and (3) fit the stated operation count directly.

For groups of sizes \(m_1,\dots,m_g\) at common shares within each group, store \(S\) by its counts in the groups, at most \(\prod_j(1+m_j)\) choices. In (1) and (2) use the multiplicities of the choices outside \(S\), and in (3) the multiplicity of subsets containing the specified candidate. This gives a polynomial bound in \(m\) for fixed \(g\) even by direct summation. A profile with one leader and equal rivals has two groups.

The complexity bounds count arithmetic operations. Exact rational operands can grow with \(n\). For near-uniform profiles one can instead use Taylor coefficients with rigorous truncation and rounding bounds.

\Needspace{14\baselineskip}\section{A normal comparison preserving the winner}\label{s18}\markright{Normal comparison}
Suppose \(X\) counts \(n\) independent votes on \(m\) names, \(2\le m\). Set \[
 H=\sqrt{n/m},\qquad z_j=(np_j-H^2)/H,\qquad
 \alpha_j=mp_j=1+z_j/H.
\] Assume \(H\ge100\) and \(|z_j|\le 10\). Write \(W\) for the winner under uniform ties. Let \(U\) be uniform on the Voronoi cell of the origin in the integer lattice of coordinate sum zero, independent of \(X\). Couple \(W\) to this jitter by choosing the member of the tie with the largest coordinate of \(U\). Symmetry makes this choice uniform and ties in the jitter have probability zero. Put \(Z=(X-np+U)/H\), and write \(\gamma\) for the standard Gaussian on this hyperplane.

\textbf{Lemma 14 (Coupling).} Maximizing \(z_j+Z_j\) implements \(W\). The relative entropy of the law of \(Z\) with respect to \(\gamma\) is at most \(\eta^2/2\), where \[
        \eta^2=\frac{0.26m+.54\sum_j z_j^2}{H^2}
                 \le \frac{m(.26+.135 B^2)}{H^2},              \tag{1}
\] and \(B\) is the range of the \(z_j\). The normal comparison maximizes \(z_j+N_j\) for \(N\) of law \(\gamma\), equivalently uses independent standard normals since a common mean does not change the ranking.

\subsection{Proof of the entropy bound}

The cell consists of vectors \(v\) in the hyperplane with \(\max v_j-\min v_j\le1\). The necessity follows by comparison with a transfer vector. Conversely, if the range is at most one and \(a\) is in the lattice, \(v\cdot a\le\|a\|_1/2\le\|a\|_2^2/2\). Its volume is \(\sqrt m\), the covolume given by the Gram determinant for the lattice basis \(e_j-e_m\), \(1\le j<m\). Thus \(U\) preserves strict count comparisons almost surely and breaks ties uniformly. It is centered, with \(\|U\|^2\le m/4\) by the variance bound for an interval. The same bound gives the last inequality of (1).

Let \(\mathcal H\) denote Shannon entropy with natural logarithms. The jittered cells have disjoint interiors and the centered counts have total variance \(n(1-\sum p_j^2)\). Direct integration now gives \[
 D_{\rm KL}=\tfrac{m-1}2\log(2\pi e H^2)-\tfrac12\log m-\mathcal H(X)
       +\frac{\mathbb E\|U\|^2-\sum z_j^2/m}{2H^2}.
\] To bound \(\mathcal H(X)=-\log n!-n\sum p_j\log p_j+\sum\mathbb E\log X_j!\), let \(\mu=np_j\), \(p=p_j\), \(q=1-p\), and \(f(s)=(s+1/2)\log s-s\). For integer \(s\ge3\) the fifth degree Taylor polynomial \(P\) at \(\mu\) lies below \(f(s)\), since \(f^{(6)}(s)=24/s^5-60/s^6>0\) on this interval. The Stirling inequalities with lower remainder \(1/(12s+1)\) and upper remainder \(1/(12s)\) give \[
 \log(s!)\ge P(s)+\tfrac12\log(2\pi)+1/(12s+1).
\] The same lower bound holds at zero, one and two, since \(\mu\ge9000\). Indeed \(P(0)=-\mu/5+\tfrac12\log\mu-137/120\) and the increase up to two is less than \(2\log\mu+6\) by the Taylor coefficients.

For \(Y=X_j-\mu\) we have \[
 \mathbb E Y^2=\mu q,\quad \mathbb E Y^3=\mu q(1-2p),\quad
 \mathbb E Y^4\ge3\mu^2q^2-2\mu,\quad
 |\mathbb E Y^5|\le\mu+10\mu^2 .
\] Indeed the fourth cumulant of a centered Bernoulli is its variance times \(1-6pq\). In the fifth moment expansion only a single index or a triple and a pair survive, and each single-index moment of degree at least two is bounded in absolute value by the variance. Taking expectations and using convexity of the remainder gives \[
 \mathbb E\log X_j!\ge f(\mu)+\tfrac12\log(2\pi)
                +\tfrac12 q-\frac{1-3p+p^2}{12\mu}-\frac{2}{\mu^2}.
\] In detail, the coefficient of \(1/\mu\) is \(-q/4-q(1-2p)/6+q^2/4+1/12\). In units of \(\mu^{-2}\) the omitted costs are bounded by \(1/6\) from the cubic, \(3/8+1/6\) from the quartic, \(11/20\) from the fifth degree term and \(1/144\) from the remainder.

The jitter second moment is \((m-1)(m+2)/(12m)\). Indeed in the sector where coordinate one is the minimum, project \((0,U_2',\ldots,U_m')\) onto the hyperplane, where the primed entries are independent uniform on \([0,1]\). This is uniform in that sector by the constant Jacobian. Taking the expected squared norm after projection gives the formula, the same for every sector.

Use the upper Stirling bound at \(n\) and the entropy identity above. The result is \[
 2H^2D_{\rm KL}\le -H^2\sum_j\log\alpha_j
   -\sum_j z_j^2/m+\frac{\sum_j 1/\alpha_j-3+2/m}{6}
   +\frac{4m}{.81 H^2}+\frac{(m-1)(m+2)}{12m}.
\] For \(|t|\le.1\) the series gives \(\log(1+t)\ge t-.539 t^2\). Also \(\sum 1/\alpha_j=m+\sum z_j^2/(\alpha_j H^2)\) since \(\sum z_j=0\). Combining the constant parts of the fraction and jitter gives \(m/4-5/12+1/(6m)\). Now \(\alpha_j\ge.9\) and \(H\ge100\) give (1). In particular one can use the coarser coefficients \(1.3,.6\) in place of \(.26,.54\) whenever convenient.

\subsection{Consequences for a selected candidate and for expected loss}

Write \(Q_j,P_j\) for the chances of winning in the count and normal experiments respectively. For an event with probabilities \(Q,P\), \[
 |Q-P|\le\eta/2,\qquad |\sqrt Q-\sqrt P|\le\eta/\sqrt2 .
\] The first bound follows from the binary relative entropy, whose second derivative in \(Q\) is at least four and which is bounded by the full entropy by conditioning. The second uses \(\int(\sqrt{d\mu}-\sqrt{d\nu})^2\le D_{\rm KL}(\mu\Vert\nu)\) by \(-\log t\ge1-t\) applied to the square root density ratio.

Conditional on a win by \(j\), the two mean noise vectors satisfy \[
 \left\|\mathbb E[Z\mid W=j]-\mathbb E[N\mid j\ {\rm wins}]\right\|
                  \le \eta/\sqrt{Q_j}.                         \tag{2}
\] Indeed the relative entropy conditional on that event is at most \(\eta^2/(2Q_j)\) by the chain rule. A normal vector conditioned on a convex set \(C\) has log moment generating function \[
    \|v\|^2/2+\log\gamma(C-v)-\log\gamma(C)
\] on the hyperplane. The last two terms form a concave function of \(v\) by log concavity under marginalization~\cite{log}, so are bounded above by their tangent at zero. Thus every centered unit projection is subgaussian with variance parameter one. Apply the entropy inequality \[
 \mathbb E_\mu f\le D_{\rm KL}(\mu\Vert\nu)+\log\mathbb E_\nu e^f ,
\] which follows by Jensen, to scaled projections and optimize the scale. The winning regions are convex, giving (2). The same reasoning for the shift from an unconditional normal to a win gives conditional mean norm at most \(\sqrt{2\log(1/P_j)}\).

For a statistic \(f\) of range at most \(B_0\), write \(\sigma\) for its standard deviation under \(\gamma\). Then \[
 |\mathbb E f(Z)-\mathbb E f(N)|\le
           \min(B_0\eta/2,\ \eta\sigma+B_0\eta^2/6).          \tag{3}
\] The first follows by the event bound. For the second center \(f\) under \(\gamma\) and use the exponential series to bound the log moment generating function at \(0<t<3/B_0\) by \(t^2\sigma^2/[2(1-tB_0/3)]\), since \(j!\ge 2\cdot3^{j-2}\) for \(j\ge2\). Use the entropy inequality at \(t=\eta/(\sigma+B_0\eta/3)\) with both signs. The limiting constant case is immediate.

Finally for a function \(f\) of finite second moments in the two experiments, Cauchy--Schwarz applied after factoring the difference of densities gives \[
 |\mathbb E f(Z)-\mathbb E f(N)|
 \le \frac{\eta}{\sqrt2}\left(
       \sqrt{\mathbb E f(Z)^2}+\sqrt{\mathbb E f(N)^2}\right). \tag{4}
\]

\clearpage
\section*{Verification and scope}\markright{Verification and scope}
\phantomsection\addcontentsline{toc}{section}{Verification and scope}

The \href{https://github.com/joshnunley/plurality-minimax/tree/v1.0.0}{verification package, version 1.0.0}, includes Lean proofs, integer and interval calculations, and their reference records. Run \texttt{python3 verify.py example} to follow one coefficient or \texttt{python3 verify.py all} for a full replay. The guide \texttt{VERIFY.md} maps each calculation to its mathematical use and lists dependencies.

\textbf{What is formalized.}
For every $m,n$, Lean proves minimaxity through the cutoff, the strict value gap and unique leading comparison below it, and the necessary conditions of Proposition~3 and Corollary~4 under benchmark attainment. It proves the pivot comparison independently of the coefficient calculation in Section~\ref{s10}. For the unrestricted endpoint and upper regime the formal result is conditional. The theorem \texttt{paper} in \texttt{VotePaper.lean} has three inputs. They separate what is calculated from what must be justified mathematically. No program output is inserted into Lean as an axiom.

\begin{enumerate}[leftmargin=*,itemsep=5pt]
\item \textbf{Exact finite checks} (\texttt{IntegerChecks}). In Section~\ref{s11} set $r=k-2$ and $L=\operatorname{lcm}(1,\ldots,n)$. The appended branch of \texttt{packed.py} computes $L/x$ times the right side minus the left side of Lean's \texttt{Table.test} at indices $(r,r)$. The program \texttt{packed\_interface.py} independently forms these coefficients from the recurrence for \texttt{Table.U} and compares every prefix for $5\le n\le100$. Lean proves the degree bounds and the passage from finite grids and signs to all field sizes and weights. At $x=1$ this also covers the ordinary sample sizes $91$ through $100$ that recur in Section~\ref{s13}.

For Section~\ref{s14}, \texttt{tail\_interface.py} checks the binomial alternatives directly at every required threshold for $3\le m\le32$ and $101\le n<1024$. It also checks rational constants for an alternative five-term estimate and a bound at 100 trials. Lean propagates these bounds to the unbounded ranges. The program \texttt{tie\_bounds.py} reproduces the estimates in the text.
\item \textbf{Recurrence bounds} (\texttt{RecurrenceBounds}). The programs \texttt{field\_anchor.cpp} and \texttt{field\_caps.cpp} compare uniform slopes and bound winning margins. Lean proves that the specified enclosures suffice, including the directions of rounding and the conversion from $\mathbb E M-n/m$ to $c_m$. The recurrence and error analyses in Sections~\ref{s14}, \ref{s15} and \ref{s17} justify the enclosures.
\item \textbf{Analytical bounds} (\texttt{AnalyticalBounds}). The remaining comparisons in Sections~\ref{s14}--\ref{s16} require the written arguments, including the normal approximation in Section~\ref{s18}. The programs \texttt{field\_bounds.py} and \texttt{tie\_bounds.py} check constants used in these arguments. The guide gives the exact remaining ranges.
\end{enumerate}

Determining the value below the cutoff for general $m,n$ remains open.

\textbf{Acknowledgment and disclosure.}
OpenAI Codex developed the arguments, programs, Lean proofs and exposition under Joshua Nunley's direction. The paper and its accompanying verification package constitute a computer-assisted proof with partial formal verification.

\end{document}